\documentclass[11pt,reqno]{amsart}
\usepackage{kiwi}
\RequirePackage[unicode,bookmarksnumbered,pdfdisplaydoctitle,
  colorlinks,allcolors=kiwilink]{hyperref}
\newcommand{\kiwititle}[2]{\title[#1]{#2}\hypersetup{pdftitle={#2}}}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\declaration}[1]{\par\addvspace{\smallskipamount}%
  \noindent\textit{#1.}\enspace\ignorespaces}
\newcommand{\provenance}{\declaration{Provenance and use of AI}}
\newcommand{\funding}{\Needspace{3\baselineskip}\declaration{Funding and competing interests}}
\newcommand{\doiref}[1]{\href{https://doi.org/#1}{doi:\nolinkurl{#1}}}
\kiwirunningheads
\usepackage{tikz}
\newtheorem{mainthm}{Theorem}
\newtheorem*{leafcor}{Corollary to Theorem 3}

\kiwititle{Embeddings into a fixed graph topology}{Approximating metric embeddings into a fixed graph topology}
\kiwiauthor
\date{January 2, 2027}

\begin{document}
\begin{abstract}
Fix a finite connected graph with at least one edge. We give a randomized algorithm of expected polynomial running time for embedding the vertex metric of a connected unweighted graph into a subdivision of the fixed graph with freely chosen positive edge lengths. The distortion is within a polylogarithmic factor of the infimum. Weighted local rounding first handles line targets. We extend it to trees by recovering positions from leaf coordinates and to general hosts by controlling changes of lift.
\end{abstract}
\maketitle
\raggedbottom

\section*{Introduction}
How well can one draw a graph metric on a prescribed network if both the locations of the vertices and the lengths of the roads are free?
Let $G=(V,E)$ be a connected unweighted graph on $n\ge2$ vertices with shortest-path metric $d$. Fix a finite connected graph $H_0$ with an edge. A target $H$ is obtained by replacing each edge of $H_0$ by a path and giving each new edge a positive length. We write $d_H$ for shortest-path distance with those lengths. Points inside an edge may always be made vertices by subdivision.

For an injection $f:V\to V(H)$ the distortion is the ratio of the largest to the smallest of the numbers $d_H(f(x),f(y))/d(x,y)$ for $x\ne y$. Rescale the lengths so the smallest ratio is one. Such a map is noncontracting, and its distortion is the largest distance between images of adjacent vertices, by the triangle inequality. Let $c$ be the infimum over all targets and injections.

\begin{mainthm}[Fixed host]\label{host}
For every fixed $H_0$ there is a randomized algorithm which, given $G$, returns a subdivision with positive rational lengths and a noncontracting embedding of distortion at most
\[
 C(H_0)c\,\log^{O_{H_0}(1)}(2n).
\]
Its expected number of bit operations is polynomial in the size of the input graph.
\end{mainthm}

The algorithm terminates almost surely. Every output satisfies the bound. The running-time polynomial may depend on the host. The formal proof gives the distortion bound $C(H_0)c\,\log^{31}(2n)$, so the exponent of the logarithm is independent of the host. Allowing zero lengths would leave $c$ unchanged. Indeed, a zero length in a finite candidate for the infimum can be replaced by an arbitrarily small positive length, since all pair distances converge and the minimum ratio is positive.

\subsection*{Earlier bounds}
For a line target, Sidiropoulos et al.~\cite{S} obtained approximation factors $O(\sqrt n)$ on unweighted graphs and $\widetilde O(n^{1/3})$ on unweighted trees. Theorem~\ref{host} improves both factors to a polylogarithm. The distinction between edge lengths in the target and in the input matters. For weighted input trees it is hard to approximate line distortion within $n^\epsilon$ for some fixed $\epsilon>0$~\cite{BCIS}.

In terms of the optimum $c$, the line algorithm in~\cite{S}
gives distortion $O(c^2)$. The same work proves NP-hardness of
approximation within some constant $\alpha>1$ on unweighted graphs.
For graphs of bounded path-length, Dragan, Köhler and Leitert~\cite{ref1}
obtain constant factors. When the target can be any tree, constant-factor
approximations are known for unweighted graph metrics~\cite{BIS,CDNRV}.
For embeddings into trees on the given point set, Nayyeri and
Raichel~\cite{NR19} give a $(1+\epsilon)$-approximation parameterized
by spread, optimal distortion and doubling dimension.

For exact algorithms parameterized by the distortion see Fellows et al.~\cite{F}, and for exact and approximate line embeddings see Nayyeri and Raichel~\cite{NR}. The latter authors also study targets of bounded treewidth~\cite{NRT}. For a host with $h_0$ vertices and an integer trial distortion $q>0$, Carpenter et al.~\cite[Theorems 5.12 and 6.1]{ref3} gave an $8^{h_0} n^{O(1)}$-time algorithm that certifies infeasibility at $q$ or returns distortion at most $64\cdot10^6q^{24}(h_0+1)^9$. They also gave an exact decision algorithm parameterized by both $q$ and the host. Here the dependence on $c$ is linear at the cost of allowing the degree of the running-time polynomial to depend on $H_0$.

\subsection*{The algorithm}
The line case in Part L isolates the rounding problem. A witness of distortion $D$ gives a clock $t_x=f(x)/D$ whose value changes by at most one on an edge. Following a shortest path between the extreme vertices sweeps the entire clock range in steps of at most one. Thus every vertex lies within $D$ of the path, a connection with the dominating paths of Dragan, Köhler and Leitert~\cite{ref1}.

\begin{enumerate}
\item Guess $D$ and the extreme vertices. Use the spanning trees of Part A to attach a price to connecting a set. A label records a rooted subtree. The load at a clock value is the total weight of labels spanning that value.
\item Solve a linear program with a pseudometric for each scale. Round inside successively smaller cells. A failed test gives a linear inequality to guide the next iterate. The first scale at which clipping loses information pays for that loss, so the error budget adds along a chain.
\item Discard thresholds of excessive load. A spreading estimate bounds how many points can occupy a ball. Here we need more, since routing through a small number of points might still be expensive. We bound the weight of labels of each diameter in the ball.
\item Perturb the coordinates by random shifts and measure the weight falling into each bin. The tuple estimate plays the role of the volume estimates in bandwidth approximation~\cite{Feige}. Tour the vertices in each bin and concatenate the tours. Try all guesses and keep the best measured layout.
\end{enumerate}

Part T replaces one clock by projections onto the edges of a tree. Two leaves determine a location even near a branch point. In Part H a cycle can give several copies of the same point. Cutting long edges at marked seams makes each local reconstruction a tree problem. Taking minima over changes of lift gives a single distance for the rounding.

\Needspace{13\baselineskip}
We collect the parameters shared by the three stages.\par
\smallskip
\noindent\begin{tabular}{@{}ll@{}}
$D,D_0$ & trial distortion and the local unit after folding\\
${\mathcal B},s_j,M$ & scale ratio, scale and partition count per scale\\
$p_e,h_e$ & weight and rounded diameter of a label\\
$p_j,q_j$ & padding radii for carriers and profile cells\\
$\sigma_j,\pi_j,\delta_j$ & relaxed, profile and rounded pseudometrics\\
$k,b$ & bounds on edge counts in a tree and in a lifted chart\\
$Z_j$ & points where local perturbations must vanish\\
$K,W$ & load budget and maximum mean stretch of an edge\\
$P_*,\Delta$ & generic polylogarithmic factor and host scale factor
\end{tabular}

\Needspace{10\baselineskip}
\section*{Part L. The line}
\setcounter{section}{0}\setcounter{theorem}{0}
\renewcommand{\theHsection}{L.\arabic{section}}
\renewcommand{\thesection}{L.\arabic{section}}

For a connected unweighted graph $G=(V,E)$ with $n\ge2$ vertices and shortest-path distance $d$, let $c$ be the least distortion into the real line. We normalize a layout $f$ to be noncontracting, so its distortion bound $D$ means
\[
 d(x,y)\le |f(x)-f(y)|\le Dd(x,y)
 \qquad(x,y\in V).
\]

\begin{mainthm}\label{line} There is a randomized expected polynomial-time algorithm returning a noncontracting layout of distortion $c\log^{O(1)}(2n)$.
\end{mainthm}

For a ball of radius $t$ the target bound is $\widetilde O(Dt/R)$ on the weight of labels of rounded diameter about $R\le t$.

At each scale, localized clock metrics can be charged to \emph{any one} of the larger scales along a chain of containing sets. We take the shortest-path closure of their minimum. To prevent its collapse we use additional path inequalities: in a true clock, either every earlier clipping preserves the required neighborhood or the \emph{first} clipping that fails has a large distance in its own prefix metric. The losses then add rather than multiply. Only chains used by the rounding have to be checked. Two further ingredients are deletion of high-load thresholds before one-dimensional coordinates are used, and directed profiles to keep remote parts of a dominating path separated.

Throughout, $P_*$ in a bound denotes a fixed polynomial in $\log(2n)$, which can increase from one occurrence to the next. All such losses below are from a bounded number of products or a sum over at most $O(\log n)$ levels, not a product of losses over the levels.

\section{A clock witness and weighted labels}

Take the polynomial list of spanning trees constructed in Part A. If $T$ is uniform on the list, then
\[
 W=\max_{xy\in E}\mathbb E_T d_T(x,y)\le P_*,
 \qquad \mathbb E_T d_T(x,y)\le W d(x,y)
\]
for every pair, by a shortest path. In particular $W$ is computable from the list.

Try integers $1\le D\le 2n$ and ordered pairs of distinct extreme vertices. This includes an optimum: first visits in a doubled-tree traversal give distortion at most $2n$; in any order the consecutive gaps can be set to the graph distances of consecutive vertices, preserving non-contraction since the sum of the gaps dominates the distance between any two vertices by the triangle inequality. The maximum expansion is attained on an edge. Fix any shortest path $(\xi_0,\ldots,\xi_m)$ between the guessed extremes, rejecting if some vertex is farther than $D$ from it. At an optimum guess, translate and orient the optimum layout so that $f(\xi_0)=0$ is the minimum and $f(\xi_m)$ the maximum. Consecutive values on the path differ by at most $D$, proving the path test by non-contraction.

Set
\[
\begin{gathered}
r(x)=d(\xi_0,x),\quad J=\lfloor m/(32D)\rfloor,\\
 a_i=\xi_{32Di}\ (0\le i\le J),\quad I(x)=\min\{J,\lfloor r(x)/(32D)\rfloor\}.
\end{gathered}
\]
We refer to $I(x)$ as the block of $x$. The path test implies
\[
 32DI(x)\le r(x)<32D(I(x)+1)+D,\qquad d(x,a_{I(x)})\le35D .
 \tag{L1}\label{eq:L1}
\]
For the distance bound, first move at most $D$ to the path, changing the radius by at most $D$, then along the path. Write $x\prec y$ when $r(y)>r(x)+D$. This includes $I(y)\ge I(x)+2$. At the optimum guess, $x\prec y$ implies $f(x)<f(y)$, since otherwise a shortest path from $\xi_0$ to $x$ has a point within layout distance $D$ of $y$.

Write $t_x=f(x)/D$ for the witness clock. Its edge jumps are at most one and its total range is at most $n$. For each anchor $a_i$ let $B_i=B_d(a_i,4096D)$. Root each listed tree $T$ at $a_i$ and take the induced forest on $B_i$, keeping the orientations toward the root. For every $w\in B_i$ create a label $e=(i,T,w)$ of weight $p_e$ equal to the reciprocal list length. Put $z_e=w$ and let $F_e$ consist of $w$ and all its descendants \emph{in the forest}. These sets are connected. Each vertex occurs as $z_e$ with total weight between 1 and 257, by \eqref{eq:L1} and the anchor spacing. The block indices of each $F_e$ have span at most 258.

Set $K=10^8 WD$. \begin{lemma}[Load]\label{load} In the witness the total weight of the labels for which a given real $u$ lies between $\min_{F_e}t$ and $\max_{F_e}t$, inclusively, is at most $K$.\end{lemma}
\begin{proof} Any such $F_e$ contains a vertex of clock in $[u-1,u+1]$. For fixed $i$ take the entire set of these clock-window vertices in $B_i$, independent of $T$. When the set is nonempty, join its first vertex to the anchor and join successive vertices in layout order by tree paths. The original distances sum to at most $4096D$ for the first connection and $2D$ for all the others by non-contraction and telescoping. The union contains the required paths. By linearity of expectation, the expected size in vertices of the union of their tree paths to $a_i$ is at most
\[
 1+W(4096D+2D).
\]
Every counted $w$ is in this union. Any two contributing anchors have graph distance at most $(8192+2)D$ by the same clock window, so there are at most 258 of them. This proves the weight bound.\end{proof}

\section{A polynomial polytope and the extra path tests}

Take the integer parameters
\[
\begin{gathered}
M=4096\lceil\log_2(2n)\rceil,\qquad {\mathcal B}=(10^8 M)^{12},\\
 N=\min\{h:{\mathcal B}^h\ge n^2\},\qquad s_j={\mathcal B}^{N-j}\ (0\le j\le N).
\end{gathered}
\]
In particular $N+1<M$, $s_0\le {\mathcal B}n^2$, and $s_N=1$. At each level $j$ use a pseudometric $\sigma_j$ on $V$ taking values in $[0,1]$. On graph edges require $\sigma_j\le1/s_j$. Impose
\[
 \begin{aligned}
 \sigma_j(x,z)&\ge\max\{\sigma_j(x,y),\sigma_j(y,z)\}
                     &&(x\prec y\prec z),\\
 \sum_e p_e(1-\sigma_j(x,z_e))&\le 10K s_j &&(x\in V),\\
 \sum_e p_e\operatorname{diam}_{\sigma_j} F_e&\le4K s_0/s_j .
 \end{aligned} \tag{L2}\label{eq:L2}
\]
For each anchor $a$ use a scalar $L_{j,a}$ on $V$ with
\[
 \begin{aligned}
 |L_{j,a}(x)|&\le \sigma_j(a,x),\\
 L_{j,a}(x)&=\sigma_j(a,x)\quad(a\prec x),\qquad
 L_{j,a}(x)=-\sigma_j(a,x)\quad(x\prec a),\\
 |L_{j,a}(x)-L_{j,a}(y)|&\le2\sigma_j(x,y),\qquad
 L_{j,a}(x)\le L_{j,a}(y)\quad(x\prec y),\\
 \sum_e p_e \operatorname{osc}_{F_e} L_{j,a}&\le 2K .
 \end{aligned} \tag{L3}\label{eq:L3}
\]
Also require differences of $L_{j,a}$ on graph edges to be at most $1/s_j$ in absolute value. Here and below oscillation is maximum minus minimum. For each $i<j$ and $b\in V$ use a further pseudometric $\chi_{j;i,b}$ satisfying
\[
 0\le\chi_{j;i,b}\le\sigma_j,\qquad
 \sum_e p_e\operatorname{diam}_{\chi_{j;i,b}}F_e\le4K s_i/s_j .
 \tag{L4}\label{eq:L4}
\]
These form a polynomial-size rational base polytope, using the usual triangle inequalities and upper variables for the diameters and oscillations, all variables bounded in absolute value by two.

\begin{lemma}[Feasibility]\label{feasible} The clock of any witnessing layout gives a feasible point of \eqref{eq:L2}–\eqref{eq:L4}.\end{lemma}
\begin{proof} Use $\sigma_j(x,y)=\min\{1,|t_x-t_y|/s_j\}$ and $L_{j,a}(x)$ equal to $(t_x-t_a)/s_j$ clipped to $[-1,1]$. For $\chi_{j;i,b}$ first project each clock onto the interval $[t_b-2s_i,t_b+2s_i]$, then use the same truncated distance at scale $s_j$. The weight estimate of L.1 integrated over the full clock range proves the last bound of \eqref{eq:L2}; integrated over the transition interval of length $2s_j$ it proves \eqref{eq:L3}, and over the interval of length $4s_i$ it proves \eqref{eq:L4}. For the middle bound of \eqref{eq:L2}, the clock interval $[t_x-s_j,t_x+s_j]$ can be covered by at most $2s_j+1$ unit intervals, each containing $z_e$ of total weight at most $K$: the same path-union argument as in L.1 applies directly to all vertices in a unit interval.\end{proof}

\emph{Path tests.} Given a list $b_0,\ldots,b_{j-1}$ of vertices, define $d_h$ for $0\le h\le j$ to be the shortest-path pseudometric on the complete graph with edge lengths
\[
 \min\big(\{\sigma_h\}\cup\{\chi_{h;i,b_i}:i<h\}\big).
 \tag{L5}\label{eq:L5}
\]
Thus $d_0=\sigma_0$, and $d_h$ uses only the prefix up to $h-1$. \begin{lemma}[Prefix inequality]\label{prefix} Every witness satisfies
\[
 \sigma_j(x,y)\le d_j(x,y)+\sum_{h<j} d_h(x,b_h).
 \tag{L6}\label{eq:L6}
\]
\end{lemma}
\begin{proof}
If $h$ is the first earlier index with $|t_{b_h}-t_x|\ge s_h$, then every preceding clipping interval contains $[t_x-s_h,t_x+s_h]$. The scalar
$\min\{1,|t_z-t_x|/s_h\}$ is unchanged by each such clipping of $t_z$, and is 1-Lipschitz for each distance used in the minimum \eqref{eq:L5}. It is therefore 1-Lipschitz for $d_h$, giving $d_h(x,b_h)\ge1$. If no such index exists, apply the argument at $j$ to get $d_j(x,y)\ge\sigma_j(x,y)$.
\end{proof}

For each list tested, compute the distances in \eqref{eq:L5} and require \eqref{eq:L6} with additive slack $1/8$ on the right. A failed test gives a linear inequality valid without slack for every witness: use the particular simple shortest paths and the particular minimizing edge choices on the right. Its left-minus-right coefficient vector has $\ell_1$ norm at most $1+(N+1)n$. We will use tests only on polynomially many \emph{realized} lists at a time. The polynomial search justifying this adaptivity is given in L.8.

\section{Sparse padded cells and deleted thresholds}

\begin{lemma}[Sparse padding]\label{pad} Given a finite pseudometric $\rho$ on at most $n$ vertices and $U>0$, put $p=U/(8M)$. In expected polynomial time for rational data one can obtain $M$ partitions of cell diameter $<U$ with these properties:

\begin{itemize}
\item For every $x$, some cell contains the closed $p$-ball about $x$.
\item In each partition every such ball meets at most $M$ cells.
\end{itemize}
\end{lemma}

\begin{proof} We use random shifts as in parallel graph decomposition~\cite{MPX}. In a trial attach independent geometric random variables $Y_b$ to the vertices, with $\Pr(Y_b\ge h)=2^{-h}$ for integers $h\ge0$. Assign $x$ to a maximizer of $Y_b-\rho(x,b)/p$, breaking ties deterministically. We discard a batch if any $Y_b>M$ and may stop its generation early in this case. Otherwise the diameter bound follows from comparison with center $x$ itself. For fixed $x$, increasing its winning center's variable by four maps every outcome injectively into outcomes with winning margin at least four, multiplying the point probability by $1/16$. Such a margin gives padding at $x$ by the triangle inequality.

For sparsity, only centers within two of the maximum score at $x$ can win anywhere on its $p$-ball. Replace the scores by integers $Q_b=Y_b-\lfloor \rho(x,b)/p\rfloor$. The relevant centers are within three of the new maximum. For each $-3\le h\le M$, conditional on the set with $Q_b\ge h$, its members independently have probability at least $1/16$ of having $Q_b\ge h+4$, by the geometric tail. Thus the probability that this set has size at least $M$ but none reach $h+4$ is at most $(15/16)^M$. Take $h=\max Q_b-3$ by a union bound; the maximum is nonnegative and is at most $M$ unless the batch is discarded. The union bounds over $M$ trials and all vertices, the geometric tail, and failure of padding in all $M$ independent trials give batch failure probability less than $1/2$. Check the conditions and resample until successful. This is an expected polynomial-time procedure using rational comparisons.
\end{proof}

\emph{Threshold deletion.} If an interval of thresholds is given and each label marks a finite union of subintervals, the integral of the total marking weight equals the weighted sum of marked lengths. Delete thresholds where the weight exceeds a chosen bound. Cumulative remaining length up to a variable argument is a nondecreasing 1-Lipschitz function, constant off the threshold interval. In the new coordinate, the total weight marking almost every retained level is at most the chosen bound: on each remaining open interval the operation is translation. Values at finitely many boundaries do not matter. All operations can be done by sorting rational endpoints.

\section{Directed profiles}

Use the parameters
\[
\begin{gathered}
\alpha=1/(100M),\quad \lambda=\alpha/10^5,\quad v_j=s_j\lambda/1000,\\
 u_j=v_j/(100M),\quad p_j=u_j/(8M),\quad q_j=v_j/(8M).
\end{gathered}\tag{L7}\label{eq:L7}
\]
Thus $p_i\ge 10s_{i+1}$ for $i<N$, and each ratio $s_j/u_j,s_j/v_j,s_j/p_j,s_j/q_j$ is at most $P_*$.

Fix $j$. Use two nets, with parameters
$\epsilon=\lambda/10$ and $\epsilon=1000\lambda$, called fine and coarse. In each net select the first anchor $a_0$ and then successively the earliest later anchor at $\sigma_j$-distance at least $\epsilon$ from the last selected, until none exists. Call these the primary anchors. Add the last anchor $a_J$ and include all anchors within 50 indices of a primary or of $a_J$, using each anchor only once per net. The primary anchors are pairwise $\epsilon$-separated by the ordered inequalities \eqref{eq:L2}.

For a net anchor $a$ make the following scalar $\beta$ (indices $j$, net and $a$ understood). In $[-\epsilon/10,\epsilon/10]$ let label $e$ mark the interval between the extrema of $L_{j,a}$ on $F_e$, intersected with the threshold interval. Delete where the weight exceeds $100K/\epsilon$. By \eqref{eq:L3} the deleted length is at most $.02\epsilon$. Set $\beta(x)$ to $s_j$ times the remaining cumulative length up to $L_{j,a}(x)$. Each $\beta$ is nondecreasing on $\prec$, varies by at most one on graph edges, and has range in $[0,.2s_j\epsilon]$. At almost every height the weight of labels whose $\beta$-range covers that height is at most $100K/\epsilon$.

\begin{lemma}[Net estimates]\label{nets}
The two nets satisfy the following separation and multiplicity bounds.

\begin{enumerate}
\item If $I(y)\ge I(x)+8$ and $\sigma_j(x,y)\ge\lambda$, some fine $\beta$ has $\beta(y)-\beta(x)\ge4v_j$.
\item Put
\[
 Z_j=\{z:\text{some } b\text{ has }|I(z)-I(b)|\ge30
                        \text{ and }\sigma_j(z,b)\le\lambda\}.
\]
If $z\in Z_j$ and $\sigma_j(z,y)\ge\alpha/2$, some $\beta$ has $|\beta(z)-\beta(y)|\ge4v_j$.
\item In one net at most $C_0=10^5$ of its $\beta$'s vary on any set of vertices whose block indices have span at most 258.
\end{enumerate}
\end{lemma}
\begin{proof}
(1) In fact there is a fine net anchor of index in $[I(x)+2,I(y)-2]$. If not, there can be no primary anchor from $I(x)-1$ to $I(y)+2$; the endpoint additions also ensure these bracketing indices exist. In that case the two bracketing anchors are within $\epsilon$ of the same preceding primary by the greedy rule. By \eqref{eq:L2} and the bracketing order, $\sigma_j(x,y)\le2\epsilon$, a contradiction. At the interior net anchor the two signed profiles have opposite weak signs and their absolute values sum to at least $\lambda$ by the triangle inequality. At least one side crosses its entire half of the threshold interval, gaining at least $.08s_j\epsilon$.

(2) By part 1 we need only handle $|I(z)-I(y)|<8$. Take a witnessing $b$ and the anchor $a$ eleven indices from $I(z)$ toward $I(b)$. It is strictly between $z,b$ under $\prec$ (in one of the orientations) and strictly beyond $y$ as well. By \eqref{eq:L2}, $\sigma_j(z,a)\le\lambda$ and hence $\sigma_j(y,a)\ge\alpha/2-\lambda$. The anchor $a$ belongs to the coarse net. Otherwise, writing $l,h$ for the smaller and larger block indices of $z,y$, the interval $[l-1,h+2]$ would be in range and free of primaries, since all its indices lie within 50 of the index of $a$ and both endpoints of the full anchor list are included. Bracketing as before would give $\sigma_j(z,y)\le2\epsilon<\alpha/2$. At $a$ the profile at $z$ has magnitude at most $\lambda$ and that at $y$ is past the central interval, giving the claim even after deletion.

(3) Indeed only a bounded number of anchors have indices between the extreme indices or within two of them. Of the anchors farther to the left, each varying one has $\sigma_j$-distance at most $\epsilon/10$ from some vertex of the set, since all profiles there have the same weak sign. Between the first and last of these varying anchors, including the endpoints, there is at most one primary: the distance between those extremal anchors is at most $\epsilon/10$ by \eqref{eq:L2}, and \eqref{eq:L2} applies again to any intervening pair. Expansion by 50 indices from primaries outside that interval adds at most 100 indices inside it, and the endpoint addition at most 101. The same argument works on the right. These bounds give the stated generous constant.
\end{proof}

Include in our coordinates each $\beta$, and for each net also
\[
 \gamma=C_0^{-1}\sum_{\beta\ \text{in that net}}\beta .
\]
Its graph-edge jumps are at most one by part 3. Let $\pi_j$ denote the pseudometric given by the maximum of all absolute coordinate differences from these profiles and their two sums at the current level.

We will need the following count on an arbitrary nonempty set $S$ of $\pi_j$-diameter at most $6t$. In a net of parameter $\epsilon$, the number of individual $\beta$ varying on $S$ is
\[
 O\big(1+t/(s_j\epsilon)\big).
 \tag{L8}\label{eq:L8}
\]
To see this, take $x,y\in S$ with minimum and maximum block index. The outer anchors are handled as in part 3. If the index span exceeds 258, then $x\prec y$. For the primaries in $[I(x)+2,I(y)-2]$ other than the first and last in this interval, both $\sigma_j$-distances to $x,y$ are at least $\epsilon$, by separation and \eqref{eq:L2}. Each such primary gives $\beta(y)-\beta(x)\ge .18 s_j\epsilon$. Every other difference in the sum has nonnegative sign, so $|\gamma(y)-\gamma(x)|\le6t$ bounds their number. Expansion by 50 only costs a constant factor, plus a bounded number near endpoints. This proves \eqref{eq:L8}.

\section{Carriers and localized rounding}

Start with $\delta_{-1}=0$. We construct $\delta_j$ as the maximum of $\delta_{j-1}$, $\pi_j$ and the absolute differences of additional scalar coordinates called bumps at level $j$. The maximum is a pseudometric, and all constituent coordinates have graph-edge jumps at most one.

At level zero the only carrier is $V$. At level $j>0$ use as carriers $C$ all cells from the partitions of L.3 for $\delta_{j-1}$ at parameter $u_{j-1}$. Thus each has diameter $<u_{j-1}$ in that pseudometric. Each occurrence of a carrier can be kept separately. For each $C$ choose a vertex $b_{j-1}\in C$ and one parent carrier at level $j-1$, the whole space if $j=1$, and otherwise a carrier padding $b_{j-1}$ by $p_{j-2}$ in $\delta_{j-2}$. A parent contains the child because $\delta_{j-2}\le\delta_{j-1}$ and $p_{j-2}>2u_{j-1}$. The resulting chain of carriers $C_h$ ending at $C_j=C$ gives a list $b_0,\ldots,b_{j-1}$ where $b_h\in C_{h+1}$. Test \eqref{eq:L6} at $j$ with slack $1/8$ for all $x,y$ for this list, restarting the search as in L.8 if any test fails. Let $d_{j,C}$ be \eqref{eq:L5} for this list; its prefix distances are precisely $d_{h,C_h}$.

Independently of how the carriers were chosen, form the cells $Q$ of the L.3 partitions of $\pi_j$ with parameter $v_j$. For each nonempty $E'=C\cap Q$ form partitions of $E'$ using the restriction of $d_{j,C}$ at parameter $\alpha/2$. Within each such partition and for every cell $A$ put, for $x\in E'$,
\[
 b_A(x)=\min\{\theta,\ d_{j,C}(x,(E'\setminus A)\cup(E'\cap Z_j))\},
 \qquad \theta=\lambda/(1000M).
 \tag{L9}\label{eq:L9}
\]
Distances to an empty set are infinite. The functions are 1-Lipschitz for $d_{j,C}$, vanish on $E'\cap Z_j$ and outside their respective cells within $E'$, and $\theta$ is at most the padding radius $\alpha/(16M)$.

Use \emph{one common deletion} on $[0,\theta]$ for the entire partition of $E'$. A label marks the union, over its cells $A$ (that is, all cells of this partition), of the intervals between the extrema of $b_A$ on $F_e\cap E'$, marking nothing if the intersection is empty. The length of the union is at most $\operatorname{diam}_{d_{j,C}} F_e$. If all points of the intersection are in one cell this follows from Lipschitz continuity. Otherwise every value at such points is at most this diameter, by comparison with a point in another cell. Since $d_{j,C}\le\chi_{j;j-1,b_{j-1}}$ for $j>0$, the weighted sum of marked lengths is at most $4K{\mathcal B}$ by \eqref{eq:L4}; the same holds at level zero by \eqref{eq:L2}. Delete where the weight exceeds $100K{\mathcal B}/\theta$, losing at most $.04\theta$. Write $\Phi$ for cumulative remaining length.

The two distances to complements below taper the coordinate to zero at the boundaries of its carrier and profile cell. For each $A$ put
\[
 \begin{aligned} f_A(x)=\min\{&s_j\Phi(b_A(x)),\\ &
                  \delta_{j-1}(x,V\setminus C),\
                  \pi_j(x,V\setminus Q)\} \quad (x\in E'),
 & f_A=0\text{ elsewhere}.\end{aligned}
 \tag{L10}\label{eq:L10}
\]
At $j=0$ omit the middle term. On $E'$ each function in this minimum has graph-edge jumps at most one, by \eqref{eq:L5}, $d_{j,C}\le\sigma_j$ and the inductive edge bounds. Crossing the boundary of $C$ or $Q$, the corresponding distance term gives the same bound. This verifies the assertion about $\delta_j$.

\begin{lemma}[Local separation]\label{separation} Suppose $x\in C$ with distance from its complement at least $s_j$ in $\delta_{j-1}$, omitting this condition at level zero. For any $y\in V$ we have
\[
 d_{j,C}(x,y)\ge\alpha
 \quad\Longrightarrow\quad \delta_j(x,y)\ge u_j.
 \tag{L11}\label{eq:L11}
\]
\end{lemma}
\begin{proof}
Take a $Q$ padding $x$ by $q_j$ in $\pi_j$. If there is $z\in E'\cap Z_j$ with $d_{j,C}(x,z)<\alpha/4$, then
$\sigma_j(z,y)\ge d_{j,C}(z,y)> \alpha/2$. Lemma~\ref{nets}(2) and the $\pi_j$-diameter $<v_j$ of $Q$ imply $\pi_j(x,y)> 3v_j$. This uses no reverse comparison of $\sigma_j$ with $d_{j,C}$. Otherwise take a partition of $E'$ padding $x$ at radius $\alpha/(16M)$ and its cell $A$ containing $x$. Then $b_A(x)=\theta$ and $y$ is not in $A$, since the cell diameter in $d_{j,C}$ is $<\alpha/2$. Thus $f_A(y)=0$, while
\[
 f_A(x)\ge\min\{.96s_j\theta,s_j,q_j\}\ge u_j.
\]
\end{proof}

\begin{lemma}[Small balls]\label{small} At every successfully completed level,
\[
 \delta_j(x,y)<u_j\quad\Longrightarrow\quad \sigma_j(x,y)<1/4.
 \tag{L12}\label{eq:L12}
\]
\end{lemma}
\begin{proof}
Take a carrier $C_j$ padding $x$ by $p_{j-1}$ if $j>0$, otherwise the whole space. At each ancestor $C_h$ with $1\le h<j$, the point $x$ is padded in $\delta_{h-1}$ by at least $p_{h-1}-u_h\ge s_h$: the parent was chosen to pad $b_h$, and $x,b_h\in C_{h+1}$. In particular $\delta_h(x,b_h)<u_h$ for every $h<j$, including zero. By \eqref{eq:L11} each $d_{h,C_h}(x,b_h)<\alpha$, and $d_{j,C_j}(x,y)<\alpha$ as well. Apply the tested \eqref{eq:L6}, obtaining an upper bound of $1/8+(j+1)\alpha<1/4$. This is why the number of earlier levels does not enter as an exponent in the error.
\end{proof}

\section{Diameter-sensitive density}

Write $\delta=\delta_N$, so $\delta\le d$. Put
\[
 h_e=\max\{1,\operatorname{diam}_{\delta} F_e\}.
\]
\begin{lemma}[Density by diameter]\label{density}
For every dyadic $1\le R\le n$, $t\ge R$ and $x\in V$,
\[
 \sum_{\substack{z_e\in B_\delta(x,t)\\ R\le h_e<2R}}p_e
 \ \le\ P_* K t/R .
 \tag{L13}\label{eq:L13}
\]
\end{lemma}
\begin{proof}

For $R=1$ even the total $z_e$-weight of the ball is at most $P_*Kt$. Choose the largest $i$ with $u_i>t$, when one exists. Then $i<N$, $s_i\le P_*t$ by $u_{i+1}\le t$ and \eqref{eq:L7}, and \eqref{eq:L12} followed by \eqref{eq:L2} gives the bound. If there is no such $i$, $s_0\le P_*t$ and one may use the total label weight $\le257n$.

For $R>1$ each label in \eqref{eq:L13} lies entirely in $S=B_\delta(x,3t)$, meaning $F_e\subset S$. Assign it to the first level $j$ at which the diameter reaches $R$. Use the profiles first if $\operatorname{diam}_{\pi_j} F_e\ge R$; otherwise use a witnessing bump at that level. There are only $N+1$ levels.

\emph{Profiles.} Even if a normalized sum $\gamma$ witnesses the diameter, some individual $\beta$ has oscillation at least $R$ on $F_e$, by Lemma~\ref{nets}(3), since at most $C_0$ summands vary there. In one net the number of relevant $\beta$'s is bounded by \eqref{eq:L8}. Each has oscillation on $S$ at most $\min\{6t,.2s_j\epsilon\}$. Integration of its retained-level weight bound thus gives a total weight at most
\[
 O\left(1+\frac{t}{s_j\epsilon}\right)
 \frac{100K}{\epsilon R}\min\{6t,.2s_j\epsilon\}
 \le P_* Kt/R.
\]

\emph{Bumps.} Take a witnessing pair in $F_e$ for \eqref{eq:L10}, with the larger value at least $R$ more than the smaller. Both points must lie in $E'$: otherwise a distance term alone differs by at least $R$, contradicting the earlier-level diameter bound or the profile priority. Moreover the smaller value must equal the first term of the minimum. Indeed if a distance term realizes it, that term must increase by at least $R$. Thus the interval between the final values, of length at least $R$, lies in the interval of raw retained values $s_j\Phi(b_A)$ on the pair (between its two endpoints). In particular
\[
 \operatorname{diam}_{d_{j,C}}F_e\ge R/s_j.
 \tag{L14}\label{eq:L14}
\]

If $3t\le q_j$, there are at most $P_*$ relevant carriers and cells $Q$ meeting $S$, by Lemma~\ref{pad}, $\delta_{j-1},\pi_j\le\delta$ and $p_{j-1}\ge q_j$ when needed. Fix a resulting $E'$ and one partition of it. All the intervals between final values charged to this partition lie in an interval of length at most $6t$. In fact if a single coordinate is used, this follows from the $\delta$-diameter of $S$. If at least two are used, each is zero at a point of $S$ where another is positive, so all are in $[0,6t]$. The common deletion guarantees weight at most $100K{\mathcal B}/\theta$ at almost every retained level, counting each label once for the union of its marked thresholds. Since every charged interval has length at least $R$, integration gives at most $6t\cdot100K{\mathcal B}/(\theta R)$ weight. This suffices after summing the $P_*$ possibilities.

If $3t>q_j$, take the largest $i<j$ with $p_i\ge3t$, if it exists. Then $s_i\le P_*t$: use $s_i={\mathcal B} s_{i+1}$ with $p_{i+1}<3t$ for $i<j-1$, or $s_i={\mathcal B} s_j$ with $q_j<3t$ otherwise. For each relevant carrier $C$, the ancestor $C_{i+1}$ meets $S$ since $C\subset C_{i+1}$ and a witnessing pair lies in $C$. There are at most $P_*$ possibilities for $C_{i+1}$ by sparsity at level $i$, hence at most this many possibilities for its chosen $b_i$. For each such choice, \emph{all} descendant distances $d_{j,C}$ are dominated by the same $\chi_{j;i,b_i}$. Charge \eqref{eq:L14} jointly to \eqref{eq:L4}, obtaining weight at most $4K s_i/R$ per choice, without a factor for the number of descendants. If no such $i$ exists, use $d_{j,C}\le \sigma_j$ and \eqref{eq:L2} to obtain $4K s_0/R$ instead; here $s_0\le P_*t$ by $p_0<3t$ for $j>0$ or $q_0<3t$ for $j=0$. This proves \eqref{eq:L13}.
\end{proof}

\begin{proposition}[Transfer to several directions]\label{transfer}
Let $Z_j\subseteq V$ be arbitrary and let $K\ge1$ be a load budget. Fix a bounded number of directions with separate nets. Use the global spreading and diameter budgets of \eqref{eq:L2}, the clipped budgets \eqref{eq:L4}, the prefix tests \eqref{eq:L6} with slack $1/8$ and the carriers and bumps of \eqref{eq:L9}--\eqref{eq:L10}. Assume total label weight at most $P_*n$. Take the geometric scales $s_j$ of Section~L.2 and positive parameters satisfying
\[
\begin{gathered}
 u_j\le\min\{.96s_j\theta,s_j,q_j\},\qquad
 \theta\le\alpha/(16M),\qquad (N+1)\alpha<1/8,\\
 p_j=u_j/(8M),\quad q_j=v_j/(8M),\qquad
 p_{j-1}\ge\max\{u_j+s_j,q_j\}\quad(j>0).
\end{gathered}
\]
Assume that $u_j,v_j$ decrease with $s_j$, that $u_N\le1$ and that the ratios between the scales $s_j,u_j,v_j,p_j,q_j$ at the same or consecutive levels and the reciprocals of $\theta,\alpha$ are bounded by $P_*$. Suppose that $\pi_j$ has unit edge bounds and satisfies
\[
 z\in Z_j,\quad \sigma_j(z,y)\ge\alpha/2
 \quad\Longrightarrow\quad \pi_j(z,y)\ge4v_j .
\]
Then \eqref{eq:L11}, \eqref{eq:L12} and the bump contribution to \eqref{eq:L13} still hold. If a profile charge of size $R$ can be assigned to an individual profile of oscillation at least $R$, with the retained load and profile count used in the proof of Lemma~\ref{density} on a bounded number of pieces of the ball, the full estimate \eqref{eq:L13} follows.
\end{proposition}
\begin{proof}
In \eqref{eq:L10} the two tapers use only the preceding rounded metric and the current profile metric. For \eqref{eq:L11} a nearby suppressed point invokes the displayed implication. Away from such points the deleted-length estimate uses only \eqref{eq:L2} and \eqref{eq:L4}. The bound $p_{j-1}-u_j\ge s_j$ preserves the padding along a chain of ancestors. Since $(N+1)\alpha<1/8$, the prefix test then proves \eqref{eq:L12} without any directional order. In \eqref{eq:L14} a new oscillation cannot be paid for by a taper alone, since both taper metrics are already present when bumps are added. The comparison $p_{j-1}\ge q_j$ gives the same small-ball and ancestor counts. For $R=1$ the total weight assumption suffices in the case $u_0\le t$, since then $n\le s_0\le P_*t$. Finally integrate the retained load separately for each direction and piece as in the profile case of Lemma~\ref{density}, then sum.
\end{proof}
\section{A line coordinate and the bin tours}

Define
\[
 A_0=10^6 M,\qquad
 H(x)= A_0 r(x)/D+\sum_{\text{all levels and nets}}\sum_{\beta}\beta(x).
\]
By Lemma~\ref{nets}(3), for every graph edge $xy$ and every label $e$,
\[
 |H(x)-H(y)|\le 1.5A_0,\qquad
 \operatorname{osc}_{F_e} H\le8192A_0+2C_0(N+1)h_e\le P_*h_e .
 \tag{L15}\label{eq:L15}
\]
If $I(y)-I(x)\ge30$, then
\[
 H(y)-H(x)\ge895 A_0,\qquad H(y)-H(x)\ge\delta(x,y).
 \tag{L16}\label{eq:L16}
\]
Indeed \eqref{eq:L1} and the sign of all profile differences prove the first bound and give domination of all individual and normalized profile differences. For a nonzero bump difference at level $j$, at least one vertex is outside $Z_j$ by \eqref{eq:L9}–\eqref{eq:L10}, hence $\sigma_j(x,y)>\lambda$. The fine net gives a profile gap at least $4v_j$, while the bump values are at most $s_j\theta\le v_j$.

We now round $\delta$ to a line coordinate by adding independent random multiples of truncated distances to cell boundaries. Write
\[
 w_R(z)=\sum_{e:z_e=z,\ R\le h_e<2R}p_e,\qquad
 K'=\max\left(257,\max_{R,x,t\ge R}\frac Rt
                   \sum_{z\in B_\delta(x,t)}w_R(z)\right)
\]
where $R$ runs over the dyadic scales of \eqref{eq:L13}. Thus $K'\le P_*K$; compute it using $t=R$ and observed distances at least $R$.

For each dyadic $U$ from $1/8$ through $2^{\lceil\log_2(2n)\rceil}$ take the L.3 partitions in $\delta$ with parameter $U$. Write $\mathcal N $ for the total number of partitions. Give each cell $A$ of each partition an independent coefficient $V_A$ uniform on the grid $\{0,1/m',\ldots,(m'-1)/m'\}$, with $m'=2^{\lceil\log_2(4n^2)\rceil}$. Put
\[
 g=2\mathcal N  H+\psi,\qquad
 \psi(x)=\sum_A V_A\min\{U/(8M),\,\delta(x,V\setminus A)\}.
 \tag{L17}\label{eq:L17}
\]
Here $U$ is the parameter of the partition of $A$. Each partition contributes a 1-Lipschitz function for $\delta$: within one cell use the distance function, and across cells the two nonnegative values separately are at most the pair distance. Thus $\psi$ is $\mathcal N $-Lipschitz.

\begin{lemma}[Weighted crowds]\label{crowds} We can arrange that for every $R$ all half-open bins $[lR,(l+1)R)$ in $g$ contain total $w_R$-weight at most $P_*K$.\end{lemma}
\begin{proof} Consider ordered tuples of distinct vertices. If a next point has distance $a$ in $\delta$ to its nonempty predecessor set, use factor
\[
 \min\{1,40M R/a\}
\]
with value one at $a=0$. The probability of all tuple entries sharing an $R$-bin is at most the product of the factors. For each nontrivial factor take $a/2\le U<a$ and a cell padding the next point at that scale. This cell has coefficient multiplier $U/(8M)$ there and zero multiplier on all predecessors by its diameter. These coefficients are distinct. After fixing all others expose the chosen coefficients in tuple order; later ones cannot alter preceding positions. The conditional interval probability is at most $1/m'+8MR/U\le40MR/a$. This works with the deterministic shift in \eqref{eq:L17}.

For fixed $y$, the sum of the factors with $a=\delta(x,y)$ weighted by $w_R(x)$ over all $x$ is at most
$C_1=1000 M K'\lceil\log_2(2n)\rceil$ by the ball of radius $R$ and the dyadic annuli out to $n$. For a set of $l$ predecessors it is at most $lC_1$, by summing over those predecessors. Thus the expected total product weight of ordered distinct $k$-tuples in common bins is at most $257n\,C_1^{k-1}(k-1)!$. A bin of weight at least $4kC_1$ contributes at least $(2kC_1)^k$, since no single vertex costs more than $257$ in the successive choices. Take $k=16\lceil\log_2(2n)\rceil$. Markov's inequality and a union bound over $R$ give failure probability below $1/2$. Check and resample the coefficients until successful.
\end{proof}

\begin{lemma}[Routing]\label{route} Given the crowd bound, the bin tours give a noncontracting layout of distortion at most $P_*D$.\end{lemma}
\begin{proof} Form half-open bins of length $4\mathcal N A_0$ in $g$. By \eqref{eq:L15} original edges are within one bin or two consecutive bins. By \eqref{eq:L16} the union of any two consecutive bins meets at most 30 consecutive radial blocks: for a more remote pair the difference in $g$ is at least $\mathcal N (H(y)-H(x))\ge895 \mathcal N A_0$. Hence for a nonempty bin $S$, with $i$ its least block index, all its points are within $35D+29\cdot32D\le2048D$ of $a_i$.

For each tree use the forest in $B_i$. An ancestor $z_e=w$ of any member of $S$ there satisfies
\[
 |g(w)-g(y)|\le P_*R
 \quad\text{for some }y\in S,\qquad
 R\le h_e<2R
\]
for the appropriate dyadic $R$, by \eqref{eq:L15}, \eqref{eq:L17} and $w,y\in F_e$. At each $R$ all such $g(w)$ lie in an interval of length at most $P_* R$, counting at most $P_*K$ weight by the crowd bound. Thus the average over the list of the number of these ancestor vertices is $\le P_*K$, summing over $R$. Choose a minimizing tree for this bin.

Join the bin vertices to their respective forest roots. Any used root other than $a_i$ has its parent outside $B_i$ and thus lies at distance precisely $4096D$ from $a_i$. From one bin member in each such component add a shortest path to $a_i$, of length at most $2048D$. These costs are bounded by the total number of already used forest edges: the paths from the chosen members to the corresponding roots each contain at least $2048D$ edges, disjoint across components. The resulting connected subgraph contains the bin and costs at most $P_*K$ edges.

Order each bin by first visits on a doubled spanning-tree tour of this subgraph. Concatenate the bin orders in increasing order, setting consecutive gaps to graph distances. This is noncontracting. No intervening bin is empty by connectedness; changing bins costs $O(D)$ by \eqref{eq:L1} and the radial support of consecutive bins. Each graph edge spans at most two bin tours and one such transition, so the distortion is at most $P_*K\le P_*D$.
\end{proof}

\section{Adaptive search and complexity}

We test only chains produced by the rounding.
\begin{lemma}[Adaptive search]\label{adaptive}
For a fixed guess let $\mathcal P\subset[-2,2]^m$ be any rational polytope with a polynomial-size description containing every witness. Suppose every witness satisfies the prefix inequalities \eqref{eq:L6} and the realized lists are generated as in L.5. In expected polynomial time one can find a point of $\mathcal P$ passing the realized tests with additive slack $1/8$ or reject the guess. A witnessing guess is never rejected.
\end{lemma}
\begin{proof}

In Part L we take the base polytope of L.2. The same argument applies to the enlarged programs in T.2 and H.5, with $n$ denoting the number of vertices used in the tests. Start at any feasible basic point, rejecting if the polytope is empty. Generate the lists at the current point $y$. There are polynomially many partitions, cells and nonempty intersections to inspect: at each level take new partitions of the entire vertex set, following only \emph{one} parent per carrier. In particular the number of lists tested is polynomial. If all tests pass, return $y$.

Otherwise take a failed path inequality, written $a\cdot x\le0$, with $a\cdot y>1/8$ and $\|a\|_2\le A=1+(N+1)n$. Set $\eta=1/(8A^2)$ and $z=y-\eta a$. For any witness $w\in\mathcal P$,
\[
 \|z-w\|_2^2\le \|y-w\|_2^2-1/(64 A^2).
\]
Euclidean projection of $z$ onto $\mathcal P$ does not increase this distance to $w$. It suffices to compute a point $y'$ in $\mathcal P$ within Euclidean distance $1/(10^4 m A^2)$ of that projection, since the diameter of $\mathcal P$ is at most $4\sqrt m$. Then
\[
 \|y'-w\|_2^2\le\|y-w\|_2^2-1/(128 A^2).
\]

For instance, minimize $Q(b)=\|b-z\|_2^2$ approximately on $\mathcal P$ by starting at a basic feasible point. At iteration $l=0,1,\ldots$ minimize the linear functional with gradient $\nabla Q(b)$ at the current point over the base polytope, obtaining a minimizing vertex $v$. Move from $b$ toward $v$ by fraction $2/(l+2)$. With this fraction denoted by $\xi$, the objective gap is at most $(1-\xi)$ times the preceding gap plus $16m\xi^2$, by the quadratic expansion and convexity. Thus after $l\ge1$ iterations the gap is at most $64m/(l+2)$ by induction. This gap bounds the squared distance to the projection from above, by its variational inequality, so polynomially many iterations suffice. The analogous projection inequality used above follows by taking the scalar product of the residual with the vector from the projection to $w$.

Restart at $y'$ after a failure. Reject after more than $2048mA^2$ failures: the initial squared distance to any witness was at most $16m$, so this cannot reject a witnessing guess. The adaptive randomness of the partitions is immaterial to this potential argument.

All base coefficients have polynomial bit lengths. The minimizing vertices of the fixed base polytope can be taken with polynomial encoding independent of the objective. The update fractions give polynomial bit lengths for their convex combinations over the polynomially many steps. At a fixed base point, shortest paths, minima, clipped lengths, profile sums, partitions and final rounding use only comparisons, sums and rational scalings of polynomial bit length. For example one may take a common denominator for all base coordinates and enlarge it by the product of the polynomially many scaling denominators; the range of every coordinate remains polynomially bounded. The number of successive graph guesses and failed tests is polynomial and the checked random procedures have bounded expected repetitions.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{line}]
For the witnessing guess, Lemmas~\ref{load} and~\ref{feasible} give the load bound and feasibility. Lemma~\ref{adaptive} therefore returns a point passing the tests. Lemma~\ref{density} gives the diameter bounds needed for Lemma~\ref{crowds}. By Lemma~\ref{route} the resulting noncontracting layout has distortion at most $P_*D$. Measure all successful layouts and take the best, including the doubled-tree fallback. The witnessing trial has $D=O(c)$, and the search and rounding have polynomial expected cost.
\end{proof}

\Needspace{10\baselineskip}
\section*{Part T. A fixed tree}
\setcounter{section}{0}\setcounter{theorem}{0}
\renewcommand{\theHsection}{T.\arabic{section}}
\renewcommand{\thesection}{T.\arabic{section}}

\begin{mainthm}\label{tree} Fix a finite tree $H_0$ with at least one edge. For an arbitrary connected unweighted input graph $G$ on $n\ge2$ vertices, let $c$ be the infimum of the multiplicative distortions of embeddings of its vertex metric into subdivisions of $H_0$, with freely chosen positive edge lengths. There is a randomized expected polynomial-time algorithm returning a noncontracting embedding into such a subdivision with distortion
\[
 c\,\log^{O_{H_0}(1)}(2n).
\]

\end{mainthm}

\begin{leafcor}
Fix $q\ge2$. The conclusion of Theorem~\ref{tree} holds with $c$ the infimum over subdivisions of all trees with at most $q$ leaves and constants depending on $q$.
\end{leafcor}
\begin{proof}
Apply Theorem~\ref{tree} to each reduced topology. A tree with $q$ leaves has at most $q-2$ branching vertices by summing degrees. Suppress vertices of degree two, try the finitely many remaining trees and take the best output.
\end{proof}

A vertex near a branch has no known arm, and several branch vertices may be close in the input graph even if the corresponding host paths are long. We do not contract such junctions. Instead we construct fractional coordinates on all host edges. To reconstruct a point, compare weighted distances to leaves: a maximizing pair selects a path, and on that path the output varies linearly with private noise from a single edge. The key is to show that the relevant private coefficient cannot be blocked unless the vertex is close, in the rounding metric, to a marked host vertex.

\section{Representatives and coarse projections}

Try all reduced tree types $H$ obtained from the minimal subtree spanned by input images, suppressing degree-two vertices. There are only finitely many, since intersecting the spanned subtree with an edge gives an interval; any such type can be realized in $H_0$ by subdividing and adding unused parts. A path type is handled by the line theorem. In the rest $H$ has $k$ edges, no vertices of degree two, and an internal vertex. The notation $P_*$ permits a fixed polynomial in $\log(2n)$ with constants depending on $H$.

Try integer $1\le D\le4n$. A doubled-tree traversal gives a line layout of distortion at most $2n$, so a witness with $D=O(c)$ is included by rounding up the bound of a sufficiently good embedding. Scale this noncontracting witness by $1/D$, obtaining a map $t$ to a metric realization of $H$ with edge jumps at most one on $G$ and $d_G(x,y)\le Dd_H(t_x,t_y)$. Interpolate each graph edge along the tree geodesic; the image contains the spanned subtree. For each host vertex $u$, including each leaf, guess one input vertex whose image is within one of $u$. Add a \emph{distinct} auxiliary vertex named $u$ to $G$ with a single unit edge to its guessed representative. There are $n^{k+1}$ choices, allowing repetitions. Let $X$ be the resulting vertex set, $n'=|X|$ and $d$ the augmented graph metric. Original distances are unchanged. Map each auxiliary vertex to its corresponding tree point. The witness has edge jumps at most one and
\[
 d(x,y)\le Dd_H(t_x,t_y)+4D \qquad(x,y\in X).
 \tag{T1}\label{eq:T1}
\]
In particular a graph path whose interpolated image passes $t_x$ has a vertex within $5D$ of $x$.

For a host edge $e=uv$ fix an arbitrary graph geodesic $P_e$ from $u$ to $v$, and set
\[
\begin{gathered}
m_e=d(u,v),\qquad \rho_e(x)=\tfrac12(d(u,x)+m_e-d(v,x)),\\
 R_e(x)=\min\{(\rho_e(x)/D-10)_+,\ (m_e/D-20)_+\}.
\end{gathered}\tag{T2}\label{eq:T2}
\]
Both coordinates lie between their endpoint values, reverse by subtraction from their total, and have graph-edge jumps at most one. The witness coordinate $t_e(x)$ is distance from $u$ along $e$ to the projection of $t_x$ to the closed edge. The $u$-side of $e$ is the component containing $u$ on deleting $e$ from the combinatorial tree, and analogously for $v$.

\begin{itemize}
\item If $t_e(x)=0$, then $\rho_e(x)\le5D$: a geodesic from $x$ to $v$ comes within $5D$ of $u$, by \eqref{eq:T1}. The reverse statement holds at the other endpoint. Thus $R_e$ takes the proper endpoint value on every auxiliary vertex. If $\rho_e(x)>10D$, then all projections on \emph{other} edges of the $u$-side equal those of $u$, and likewise $R_g(x)=R_g(u)$ on each such edge $g$.
\item If $\rho_e(y)>\rho_e(x)+10D$, then $t_e(x)\le t_e(y)$. Otherwise both projections would have to be interior by the preceding endpoint bounds. Then the points themselves are on $e$; a shortest graph path $u$ to $x$ passes within $5D$ of $y$ and one from $v$ to $y$ within $5D$ of $x$. Substitution in \eqref{eq:T2} contradicts the gap.
\item Every $x$ with $t_x$ on the closed edge $e$ is within $5D$ of $P_e$. The path index of such a nearby vertex differs by at most $5D$ from $\rho_e(x)$ since $\rho_e$ is 1-Lipschitz.
\end{itemize}
\begin{lemma}[Coarse control]\label{coarse} For every pair in the augmented graph,
\[
 d(x,y)\le 50kD+\sum_{e\in E(H)}|\rho_e(x)-\rho_e(y)|.
 \tag{T3}\label{eq:T3}
\]
\end{lemma}
\begin{proof}
Split the tree path between the images at intervening host vertices. For a portion in one edge use the corresponding two graph vertices (an endpoint of the whole trip or an auxiliary vertex) and route via $P_e$, paying at most $20D$ plus the difference of their $\rho_e$ values. Replacing an intervening endpoint's value by that of $x$ or $y$ on its side costs at most $5D$ each. Coincident images are covered directly by \eqref{eq:T1}.
\end{proof}

Check the observable conditions: \eqref{eq:T3}, coverage by the $5D$-neighborhoods of the geodesics, the stated endpoint values of $R_e$ at auxiliary vertices and the forced $R_g$ equalities in the first bullet, in both orientations. Reject on failure. The assertions about unknown $t_e$ are used only to verify feasibility.

\section{Local labels and the base polytope}

Set $\Delta=10^9(k+1)^4$ and $C_0=10^6\Delta$. On each $P_e$ take both endpoints and intermediate anchors so that all gaps are between $32D$ and $64D$ except when the whole path is shorter than $32D$. One can take multiples of $32D$ and merge a short final piece with the preceding gap. Every vertex is within $70D$ of an anchor. Use the spanning-tree list from L.1 on the augmented graph, with stretch bound $W$. At each anchor take a ball of radius $100\Delta D$, with the labels of L.1: for each listed tree rooted there use the induced forest in the ball; a label $a$ is a vertex $z_a$ in this forest, with descendant set $F_a$ including itself, and weight $p_a$ reciprocal to list length. Each vertex is a label vertex with weight at most $Q=100k\Delta$, since on each geodesic its ball centers lie in a subpath of length at most $200\Delta D$. Its weight is at least one.

Take $K=10^9(k+1)^5\Delta^2 W D$. In the witness let $J_a$ be the minimal subtree containing the images of $F_a$. For any fixed target point the weight of labels with $J_a$ containing it is at most $K/(100k)$. Indeed the interpolated forest subtree is connected, so each such $F_a$ has a vertex within target distance one of the point. Fix a ball and take all such vertices in it independently of the listed tree. They connect to the anchor in the augmented graph at cost at most $10^3(k+1)\Delta D$: in each host edge their \emph{original} vertex images lie in an interval of length at most two, so order within it at cost at most $2D$ by original non-contraction; connect each group and each of the at most $k+1$ auxiliary vertices individually to the anchor at cost at most $100\Delta D$ per group or auxiliary vertex. The expected union of tree paths to the fixed terminals uses at most one plus $W$ times that cost in vertices. It contains every counted label vertex for that ball. Contributing anchors are pairwise within graph distance $200\Delta D+6D$ by \eqref{eq:T1}, so at most $100k\Delta$ anchors contribute. These estimates prove the bound. The same argument bounds the total weight of label vertices mapping into a unit-radius target ball by $K/(100k)$.

Use $M,{\mathcal B},N,s_j$ of L.2 with $n'$ replacing $n$ and with $M$ increased to $4096(k+1)^2\lceil\log_2(2n')\rceil$ before defining the others. Use on $X$ the base variables $\sigma_j,\chi_{j;i,b}$ and constraints \eqref{eq:L2}, \eqref{eq:L4} \emph{without} the order part of \eqref{eq:L2}, keeping the edge bound. Keep the path tests \eqref{eq:L5}–\eqref{eq:L6} with the same slack and the adaptive search of L.8.

For their witness take $\sigma_j(x,y)=\min(1,d_H(t_x,t_y)/s_j)$. For $\chi_{j;i,b}$ first collapse the complement of the open target ball of radius $2s_i$ about $t_b$ to one point (minimum of original distance and sum of distances to the complement, using infinity for the empty set), then scale and cap. The length of a tree path after collapse is bounded by its length in the ball. Integration of the load on $J_a$ proves the diameter budgets: target length in the ball is at most $4ks_i$, and total target length at most $kn'$ by connectedness and the edge bound on the spanned subtree. A target ball of radius $s_j$ is covered by at most $k(2s_j+1)$ unit balls, proving the volume constraint. As in L.2, when all earlier centers are close, the radial distance from the starting point divided by the current scale and capped at one is constant on each earlier collapsed set. This gives the identical first-failure proof of \eqref{eq:L6}.

For each host edge $e=uv$ at each level add a pseudometric $\sigma_{j,e}$ satisfying
\[
 0\le \sigma_{j,e}\le\sigma_j,\qquad \sigma_j\le \sum_e\sigma_{j,e}.
 \tag{T4}\label{eq:T4}
\]
The witness uses capped distance in $t_e$ divided by $s_j$; tree distance is the sum of the uncapped edge-coordinate differences. For each pair of points forced to have equal $t_e$ by the endpoint rule preceding Lemma~\ref{coarse} impose zero $\sigma_{j,e}$-distance. Explicitly, every auxiliary vertex on the $u$-side is at zero distance from $u$ in this pseudometric; if $\rho_e(x)>10D$, require $\sigma_{j,g}(x,u)=0$ on every edge $g$ of the $u$-side. Apply also the reversed rules.

Order points for edge $e$ by $x\prec_e y$ if $\rho_e(y)>\rho_e(x)+10D$, additionally putting $u$ first and $v$ last (strict order for distinct points). Impose the order part of \eqref{eq:L2} for $\sigma_{j,e}$ in this order, and the signed scalar constraints \eqref{eq:L3}, including their separate graph-edge jump bound, at every anchor along $P_e$ with this pseudometric and order. These are valid by T.1: take signed clipped differences of the projected clocks as in L.2. An interval of projected values on $F_a$ with positive length has its interior along $e$ in $J_a$. The load estimate thus proves the same oscillation budget \eqref{eq:L3} by integration.

\section{Directional profiles and suppression}

Use $\alpha=1/(100M)$ and modify the smaller parameters of L.4–L.5 to
\[
\begin{gathered}
\lambda=\alpha/(10^5 k),\quad v_j=s_j\lambda/(1000 k),\quad u_j=v_j/(100M),\\
 p_j=u_j/(8M),\quad q_j=v_j/(8M),\quad \theta=\lambda/(1000 k M).
\end{gathered}
\]
The required $p_j\ge10s_{j+1}$ for $j<N$ and all polylogarithmic scale ratios still hold. Use the L.4 nets, expanded by 50 indices and including both endpoints, on \emph{each} host edge with its own $\sigma_{j,e},\prec_e$. The fine and coarse parameters are $\epsilon=\lambda/(10k)$ and $\epsilon=1000\lambda$. The individual $\beta$ coordinates, including threshold deletions, are as there. For each net include the sum divided by $C_0$, and let $\pi_j$ be the maximum absolute difference over all these coordinates at the level.

\begin{lemma}[Directional profiles]\label{directions}
For each edge the following assertions hold.
\begin{enumerate}
\item If $|\rho_e(x)-\rho_e(y)|\ge1000D$ and $\sigma_{j,e}(x,y)\ge10\epsilon$, an individual $\beta$ in that net has difference at least $.08s_j\epsilon$. For a pair consisting of an endpoint and any vertex the same conclusion holds without the $\rho_e$ gap, using the endpoint's own profile and the endpoint order.
\item For one net at most $C_0$ profiles vary on a graph edge or on any $F_a$. The normalized sums have graph-edge jumps at most one. On any set of $\pi_j$-diameter $\le6t$ the number varying per net is $O_H(1+t/(s_j\epsilon))$.
\end{enumerate}
\end{lemma}
\begin{proof}
(1) The anchors between the two positions, omitting those within $10D$ of either position, must include a net anchor. Otherwise even the bracketing anchors immediately more than $10D$ outside the two positions exist, by endpoint expansion, and are covered by the same preceding greedy primary within $\epsilon$, as in L.4. This contradicts the ordered inequalities by comparison through that primary. The signed central transition then gives the jump.

(2) The span in $\rho_e$ is at most $200\Delta D$ on either set. Within this range and $10D$ of it the anchor spacing gives the count. On each exterior side the first and last varying anchors are within $\epsilon/10$ in $\sigma_{j,e}$ by their common sign and \eqref{eq:L2}; the interval between them contains at most one primary. Expansion adds only a bounded number as in Lemma~\ref{nets}(3). The normalized sums divide by $C_0$, giving the edge bound. For the last estimate we argue as in \eqref{eq:L8}. Take the extreme $\rho_e$ values and, when far apart, all interior primaries strictly bracketed under $\prec_e$ except the first and last give jumps at least $.18s_j\epsilon$ between those points. Outside anchors obey the preceding exterior bound.
\end{proof}

Call a pair remote in projection if some $e$ has $|\rho_e(x)-\rho_e(y)|\ge10^4D$. For L.5 use the suppression set
\[
 Z_j=\{z:\exists b\ \ \sigma_j(z,b)\le\lambda,\quad
           b\text{ auxiliary or }(z,b)\text{ remote in projection}\}.
\]
If $z\in Z_j$ and $\sigma_j(z,y)\ge\alpha/2$, we have $\pi_j(z,y)\ge4v_j$. To see this take an edge $g$ with $\sigma_{j,g}(z,y)\ge\alpha/(2k)$ by \eqref{eq:T4}. If the witness $b$ is auxiliary then $z$ is within $\lambda$ in this pseudometric of an endpoint of $g$. This also holds when $b$ witnesses a remote pair on an edge $e\ne g$: one of $z,b$ is forced to the appropriate endpoint on $g$ by the side conditions. In either case the endpoint profile in the coarse net separates this endpoint from $y$. Its change from the endpoint to $z$ is at most $2s_j\lambda$ by \eqref{eq:L3}, so the bound follows.

In the remaining case the remote gap is on $g$ itself. Take two path anchors strictly between $z,b$ under $\prec_g$, near the quarter and three-quarter positions of the gap. They are more than $2000D$ apart in $\rho_g$. Each is within $\lambda$ of $z$ in $\sigma_{j,g}$ by order. One anchor has $\rho_g$ gap at least $1000D$ from $y$ and pseudometric gap at least $\alpha/(2k)-\lambda$. Its comparison with $y$ in the coarse net therefore gives a profile jump at least $.08s_j(1000\lambda)$, which again transfers to $z$ with loss at most $2s_j\lambda$.

\begin{lemma}[Tree density]\label{treedensity}
Let $\delta$ be the maximum of the pseudometric $\delta_N$ constructed as in L.5 with the data of T.2--T.3 and the absolute differences of all $R_e$. Then $\delta\le d$ and, writing $h_a=\max(1,\operatorname{diam}_{\delta}F_a)$,
\[
 \sum_{\substack{z_a\in B_\delta(x,t)\\ R\le h_a<2R}}p_a\ \le\ P_* K t/R
 \qquad (1\le R\le n'\text{ dyadic},\ t\ge R).
 \tag{T5}\label{eq:T5}
\]
\end{lemma}
\begin{proof}
First work before adjoining the radial coordinates. In Proposition~\ref{transfer}, the global and clipped budgets are those of T.2 with $K=10^9(k+1)^5\Delta^2WD$. Here $u_j=s_j\theta/100$ and $q_j\ge u_j$, while $p_{j-1}=\mathcal B u_j/(8M)$ dominates both $s_j+u_j$ and $q_j$ by the choice of $\mathcal B$. The remaining ratios are polynomial in $M,k$, $(N+1)\alpha<1/8$ and the bounded overlap of anchor balls gives total weight $O_H(n')$. The prefix tests use the base distance, independently of the directions. The implication for $Z_j$ was proved above, and the estimates of Lemma~\ref{directions} for the $2k$ nets give bounded multiplicity, retained load and the count \eqref{eq:L8} in each direction. For a normalized sum, oscillation $R$ requires some summand to oscillate by at least $R$, by the bound $C_0$ on varying terms on a label. Thus \eqref{eq:L13} holds before enlargement. Adding the radial coordinates preserves edge jumps at most one.
Each $R_e$ has oscillation at most $200\Delta$ on $F_a$ by \eqref{eq:T2}, so larger diameter classes are unchanged and smaller ones use the total ball-weight bound from \eqref{eq:L13} at scale one, with a constant loss.
\end{proof}

\section{Edge scores}

Put $\tau=10C_0M$. For each edge in one fixed orientation define
\[
 b_e(x)=\tau  R_e(x)+\sum_{j,\ \beta\text{ on }e}(\beta(x)-\beta(u)),\qquad
 L_e=b_e(v).
\]
Use $L_e-b_e$ in the reverse orientation. Thus $0\le b_e\le L_e$ and every $b_e$ is $2\tau$-Lipschitz for $\delta$, by the normalized sums. If a side condition in T.2 forces equality to the relevant endpoint, this equality holds also for $b_e$, by \eqref{eq:L3} and the checks on $R_e$.

\begin{lemma}[Score separation] The scores control the rounded metric as follows.
\[
\begin{gathered}
\delta(x,y)\le \max_g |b_g(x)-b_g(y)| \\
\text{if either point is auxiliary or the pair is remote in projection}.
\end{gathered}\tag{T6}\label{eq:T6}
\]
\end{lemma}
\begin{proof}
On each edge all summands have the same sign of change: in the auxiliary case one endpoint value is used, and for a remote difference on $e$ we have order on $e$ and the side conditions on all other edges. Thus every profile difference, normalized sum difference and $R_g$ difference is dominated. A nonzero localized bump difference at level $j$ has size at most $s_j\theta$, and requires $\sigma_j(x,y)>\lambda$ by suppression. For an edge $g$ with $\sigma_{j,g}(x,y)>\lambda/k$, apply the fine-net jump estimate. On the remote edge use the large gap, and on any other edge compare with an endpoint, since one of $x,y$ is forced there. This also works for an auxiliary pair. The jump dominates $s_j\theta$, proving \eqref{eq:T6}.
\end{proof}

Call $e$ long if $m_e\ge10^5D$. For each edge $g$ form a forbidden set $Y_g$: include every auxiliary vertex and every $y$ such that for some long $e=uv\ne g$, oriented with $g$ on the $u$-side,
\[
 \rho_e(y)\ge10^4D.
 \tag{T7}\label{eq:T7}
\]
Take the partitions of \eqref{eq:L17} on $(X,\delta)$ with the same scales and padding, using $n'$ instead of $n$; let $\mathcal N $ be their total number. For each $g$ take an independent perturbation $\psi_g$ as in \eqref{eq:L17}, putting $Y_g$ in the distance formula:
\[
 \psi_g(x)=\sum_A V_{g,A}\min\{U/(8M),\,\delta(x,(X\setminus A)\cup Y_g)\}.
 \tag{T8}\label{eq:T8}
\]
Here $A$ is a partition cell at scale $U$, and all coefficients are independent uniform on the grid there. Thus $\psi_g$ is $\mathcal N $-Lipschitz for $\delta$ and zero on $Y_g$.

Set $A_0=100k\mathcal N $. Give all host edges nominal lengths $\ell_e=A_0L_e$. Root the combinatorial tree at an internal vertex, and in orientations away from that root use scores
\[
 a_e(x)=A_0 b_e(x)+\psi_e(x).
\]
For this definition take the fixed orientations of the perturbations to be root-away. In the opposite direction use $\ell_e-a_e(x)$, i.e. negate the perturbation. On terminal edges, oriented toward the leaf, first use the same formula for $a_e$, then extend their actual lengths beyond the nominal $\ell_e$ as specified below, keeping these outward scores unchanged.

\section{Reconstructing a point by two leaves}

Contract any internal edges of length zero in the temporary metric. Write $o$ for the internal root. For each leaf $l$ put $S_l(x)=\sum_{e\in o\leadsto l}a_e(x)$ using the path orientations. Temporarily extend the terminal edges, each to length
\[
 100k(1+\max_e\ell_e+\mathcal N n').
\]
This dominates the absolute sums of scores along any root-to-leaf path, since \eqref{eq:T8} vanishes on auxiliary vertices and $\delta\le d$. Write $d_*$ for the resulting tree distance. For input point $x$ minimize over tree points $p$
\[
 \max_l\{d_*(p,l)-r_l(x)\},\qquad
 r_l(x)=d_*(o,l)-2 S_l(x).
 \tag{T9}\label{eq:T9}
\]
\begin{lemma}[Balancing leaves]\label{balance}
The minimizer $g(x)$ in \eqref{eq:T9} is unique and is found by balancing two distinct leaves. Consider an edge $e=uv$ oriented from an internal $u$. Use $l\in A$ or $l\in B$ for leaves on the $u$- or $v$-side, respectively. The coordinate of $g(x)$ projected onto this edge, measured from $u$, is
\[
 [Z_e(x)]_{[0,\ell_e^*]},\qquad
 Z_e(x)=
 \max_{l\in B}\sum_{f\in u\leadsto l}a_f(x)
 -
 \max_{l\in A}\sum_{f\in u\leadsto l}a_f(x),
 \tag{T10}\label{eq:T10}
\]
where $\ell_e^*$ denotes actual length after extension and brackets mean clipping.
For an auxiliary vertex $u$, $g(u)$ is its nominal host vertex (the pre-extension position for a leaf). The map $g$ is $U_0$-Lipschitz for $\delta$ with
\[
 U_0=10 k^2 A_0 \tau  .
 \tag{T11}\label{eq:T11}
\]
\end{lemma}
\begin{proof}
A minimizing point $g(x)$ is the balancing point of a pair of \emph{distinct} leaves maximizing $d_*(l,l')-r_l(x)-r_{l'}(x)$, allowing self-pairs in the comparison. Indeed all self-pairs are strictly inferior: by the extension, their values are at most $-2$ times the terminal length plus $4k(\max_e\ell_e+\mathcal N n')$, while the value for a distinct pair is at least $-2k\max_e\ell_e-4k(\max_e\ell_e+\mathcal N n')$. For half the maximum $s$, the numbers $r_l(x)+s$ are nonnegative radii of pairwise intersecting balls. Such balls in a tree have common intersection: root the tree and choose the deepest of their nearest points to the root; a shared point of its ball and any other shows that this nearest point lies in the other ball too. For a maximizing pair the radii sum exactly to the distance, forcing a unique point on the joining path, also when zero-length edges have been contracted. This proves the formula and gives a finite computation.

At $u$ the quantities $d_*(u,l)-r_l(x)$ equal twice these path sums plus a term independent of $l$: moving the root across one internal edge changes the common term but not this property, by the reverse-score rule. Along $e$ the two maxima in \eqref{eq:T9} have slopes $-1$ and $+1$. Their balancing point, clipped to the interval, gives the projection: moving off the edge in either component increases the distances to all leaves on the opposite side by the distance moved from the endpoint. Equivalently, the restriction to the edge is minimized at the projection since \eqref{eq:T9} is convex on every tree path. Formula \eqref{eq:T10} works rooted at any internal vertex, regardless of the original root.

For an auxiliary vertex $u$, each $a_e(u)$ is its nominal projection coordinate, so in \eqref{eq:T9} the residuals at that point are all equal, with a balancing pair on opposite sides, using the extended portion at a leaf. This also follows from \eqref{eq:T10}. Each $a_f$ is $(2A_0\tau +\mathcal N )$-Lipschitz for $\delta$. Summing the coordinate bounds from \eqref{eq:T10} over the edges gives \eqref{eq:T11}.

\end{proof}

\section{Gap estimates and available perturbations}

\begin{lemma}[Gaps]\label{gaps}
Let $e=uv$ be long, with $u$ internal, and suppose $\rho_e(y)-\rho_e(x)\ge10^4D$. Let $P$ be the maximum of the $b_f(x)$ over the edges on the $u$-side oriented away from $u$, and $Q'$ the maximum of the $b_f(y)$ on the $v$-side oriented away from $v$, using zero for the empty maximum. Put $\Delta_e=b_e(y)-b_e(x)\ge0$.
Then
\[
 Z_e(y)-Z_e(x)
 \ \ge\ A_0(\Delta_e+P+Q')-(2k+1)\mathcal N \delta(x,y)
 \ \ge\ (A_0/2)(\Delta_e+P+Q').
 \tag{T12}\label{eq:T12}
\]
After clipping, the projected coordinate gap is at least $A_0\Delta_e/2$. In particular, measured from the internal endpoint $u$,
\[
 \rho_e(y)\ge10^4D\quad\Longrightarrow\quad
 \operatorname{proj}_e g(y)\ge(A_0/2)b_e(y)>0
 \tag{T13}\label{eq:T13}
\]
For arbitrary $x,y$,
\[
 d(x,y)>\Delta D\quad\Longrightarrow\quad d_*(g(x),g(y))>100 U_0 .
 \tag{T14}\label{eq:T14}
\]
\end{lemma}
\begin{proof}
Every score on the $v$-side at $x$, taken away from $v$, is zero; both its unperturbed value and its noise vanish by T.2 and \eqref{eq:T7}. Similarly on the $u$-side at $y$. Hence by \eqref{eq:T6}
\[
 \delta(x,y)\le\max\{P,Q',\Delta_e\}.
\]
In \eqref{eq:T10} the maximum on the $u$-side at $x$ is at least $A_0P-k\mathcal N \delta(x,y)$ by extending the appropriate edge to a leaf and using that the perturbations vanish at $y$. The analogous lower bound on the $v$-side at $y$, for paths starting at $v$, is $A_0Q'-k\mathcal N \delta(x,y)$ (zero if $v$ is a leaf). Subtracting the competing path sums proves \eqref{eq:T12}.
Apply this also with $x$ replaced by $u$ and with $y$ replaced by $v$. We have $Z_e(u)=0$ and $Z_e(v)=\ell_e$ by the scores of the auxiliary vertices, even before clipping. Consequently
\[
 Z_e(y)\ge(A_0/2)b_e(y),\qquad
 \ell_e-Z_e(x)\ge(A_0/2)(L_e-b_e(x)).
\]
Together with \eqref{eq:T12} and $\ell_e^*\ge\ell_e$ these show the projected coordinate gap \emph{after clipping} is at least $A_0\Delta_e/2$. Comparing $y$ with $u$ gives \eqref{eq:T13}.

If $d(x,y)>\Delta D$, then \eqref{eq:T3} gives some edge with $\rho_e$ gap greater than $10^8 k^3D$. Indeed the largest gap is greater than $(\Delta-50k)D/k$ and $\Delta=10^9(k+1)^4$. This edge is long. Orient it from an internal endpoint and exchange points if necessary. The $\tau  R_e$ term alone gives $\Delta_e\ge \tau(10^8 k^3-20)$ by \eqref{eq:T2}, since the profiles have the same direction. The clipped gap is therefore greater than $100U_0$, proving \eqref{eq:T14}.

\end{proof}

\begin{lemma}[Available noise]\label{available}
If $g(x)$ lies on edge $g_0$, endpoints allowed, then
\[
 \delta(x,Y_{g_0})\ \ge\ \frac{\delta(x,V(H))}{C_2},
 \qquad C_2=10(1+\tau +U_0).
 \tag{T15}\label{eq:T15}
\]
\end{lemma}
\begin{proof}

The right-hand distance is to the auxiliary vertices. To prove this take $y\in Y_{g_0}$ not auxiliary. It has a separating long edge $e=uv$ as in \eqref{eq:T7}; $u$ is internal since there is an edge $g_0$ on its side. The $e$-coordinate of $g(x)$ is zero. By \eqref{eq:T11} and \eqref{eq:T13},
\[
 \rho_e(x)<10^4D,\qquad b_e(y)\le (2U_0/A_0)\delta(x,y).
\]
Hence $b_e(x)$ is at most $(2\tau +2U_0/A_0)\delta(x,y)$. Every $b_f$ on the $u$-side at $y$ equals its value at $u$; those at $x$ differ from these by at most $2\tau \delta(x,y)$. Every $b_f$ on the $v$-side at $x$ equals its value at $u$ since $m_e-\rho_e(x)>10D$. Apply \eqref{eq:T6} to the pair $x,u$. This proves $\delta(x,u)\le C_2\delta(x,y)$, giving \eqref{eq:T15}. Note that \eqref{eq:T15} holds for \emph{every} choice of the random coefficients realizing that edge location.
\end{proof}

\section{Anti-concentration in the reconstructed tree}

For each $x$, select a maximizing pair in \eqref{eq:T9} and one edge on its path containing $g(x)$; ties are resolved arbitrarily using the combinatorial path, also for zero-length edges. Assign the vertex to this edge.

\begin{lemma}[Bin weights]\label{treebins} With bounded expected repetitions the perturbations can be chosen so that the assigned weight of each diameter class $R$ in any bin of width $R$ is at most $P_*K$.\end{lemma}
\begin{proof}
For a fixed pair and assigned edge $e$, the distance along $e$ to the point is an affine expression in the scores, using the balance equation
\[
 d_*(l,g(x))=\tfrac12(d_*(l,l')+r_l(x)-r_{l'}(x)).
\]
Exactly one of the two root paths to $l,l'$ uses $e$. Thus $\psi_e(x)$ has coefficient $+1$ or $-1$ in this affine expression. The event requires the \emph{unclipped} expression to give the location, including if at an endpoint. This last fact avoids an atom problem with using \eqref{eq:T10} alone.

For each dyadic $R$ of \eqref{eq:T5} use weights $w_R(z)=\sum_{a:z_a=z,\ R\le h_a<2R}p_a$. As in L.7 compute the maximum $K'$ of $Q$ and the ratios $(R/t)\sum_{z\in B_\delta(x,t)}w_R(z)$ for $t\ge R$. By \eqref{eq:T5} we have $K'\le P_* K$. We claim that the coefficients in \eqref{eq:T8} can be chosen in expected polynomial time so that, for every $R$ and each edge, the assigned points in any half-open bin of width $R$ (grid starting at its initial endpoint, including a final bin for the last endpoint as needed) have weight at most $P_*K$.

Fix a leaf pair and assigned edge $e$. Consider an ordered tuple of distinct vertices, with a common bin requested. At each point $x$ after the first let $a$ be its distance in $\delta$ to predecessors \emph{and all auxiliary vertices}. The conditional-factor argument of L.7 now uses
\[
 \min\{1,40MC_2 R/a\}
\]
with one at $a=0$. Indeed, for a nontrivial factor take $a/2\le U<a$ dyadic and a cell padding $x$ there. If $\delta(x,Y_e)<a/C_2$ the assignment is impossible by \eqref{eq:T15}, regardless of coefficients. Otherwise the private coefficient in \eqref{eq:T8} has multiplier at least $U/(8MC_2)$ at $x$ and zero at earlier points. These coefficients are distinct and can be exposed in order after fixing all others. For the given pair the affine expressions at earlier points do not depend on later private coefficients. We only need the affine expressions to hit a common bin (in each fixed combinatorial pair and assigned edge, orient distances from the same endpoint); we \emph{do not condition} on the maximizing pairs or edge assignments themselves. The bin for the first expression is fixed once its value is known, and the grid probability for each subsequent one is at most $1/m'+8MC_2R/U\le40MC_2R/a$, where $m'$ is the same grid denominator as in \eqref{eq:L17} for $n'$. This proves the product bound.

For completeness let $C_3=1000(k+2)MC_2 K'\lceil\log_2(2n')\rceil$. The sum of the factors with weight $w_R$ over the next vertex after $i\ge1$ predecessors is at most $iC_3$ by \eqref{eq:T5} with the observable $K'$, using the radius-$R$ balls and dyadic annuli at the $i+k+1$ centers. For tuples of length $l=32\lceil\log_2(2(k+1)n')\rceil$ the expected product weight in common bins for this assignment is at most $Qn'C_3^{l-1}(l-1)!$. A bin with at least $4lC_3$ weight in the assignment contributes at least $(2lC_3)^l$ by successive choices, since single vertices weigh at most $Q$. Markov's inequality summed over scales, pairs and edges gives failure probability less than $1/2$. Check the assignments and resample until successful. Summing over the pairs proves the claim.
\end{proof}

\section{Routing on a fixed topology}

\begin{lemma}[Tree routing]\label{treeroute} Given the weights of Lemma~\ref{treebins}, the bin tours yield distortion at most $P_*D$ on a subdivision of the host tree.\end{lemma}
\begin{proof}
Use temporary bins of width $4U_0$ on each actual host edge in the chosen root orientation. Put original graph vertices in the bins according to their assignments. For ordering purposes, internal auxiliary vertices are instead kept as fixed junctions; their locations are exactly the corresponding nominal junctions. Auxiliary leaves need not be in the final layout.

Within a nonempty bin $S$, all original vertices have pairwise graph distances at most $\Delta D$ by \eqref{eq:T14}. Choose an anchor within $70D$ of one such vertex, so all are within $2\Delta D$ of this anchor. Use the forest in its ball. As in L.7, any ancestor label of a bin vertex has its own $z_a$ within tree distance at most $2U_0R$ of $g(S)$ if $R\le h_a<2R$, by \eqref{eq:T11}. On each of the $k$ edges this neighborhood is covered by $O(1+U_0)$ bins of the width $R$ used in T.7: it lies within distance $6U_0 R$ of one fixed position in $g(S)$. Thus the total weight of such ancestors is at most $P_*K$, summing also over $R$. Choose a minimizing listed tree. Additional connections to the anchor for components rooted at the boundary of the ball are paid for by disjoint used forest paths of length at least $98\Delta D$, as in L.7. Order $S$ by first visits on a doubled spanning-tree tour in this connected subgraph. Its total cost in graph distances is at most $P_*K$.

Along each host edge concatenate these bin orders starting from its initial junction and ending at its other junction if internal. Give each consecutive gap its graph distance. A terminal edge ends at its last original vertex if any, adding an unused positive continuation if necessary. Thus all internal junctions use distinct auxiliary vertices. Each edge has positive length after routing, even if its temporary length was zero: for an empty internal edge use the graph distance between its two junctions. Tree paths now give non-contraction by the triangle inequality in the augmented graph.

To bound the jumps, consider first consecutive bins. Along an edge between two consecutive listed positions in \emph{different} bins, or between a junction and the next listed position, there are no assigned original vertices strictly inside a skipped entire bin. The temporary geometric gap between successive nonempty bins or a junction and the next nonempty bin is at most $12U_0$: indeed a graph path between the positions' vertices has successive image jumps at most $U_0$ and must traverse the intervening segment. A shortest graph path has no internal auxiliary vertices because all auxiliary vertices are pendant in the augmented graph. Any original vertex whose image lies strictly inside a positive-length edge is assigned to that edge. Thus an empty full bin in the intervening open edge is impossible. The same argument covers an empty internal edge between junctions, and arbitrary endpoint ties do not affect the bound. It follows from \eqref{eq:T14} that each such transition costs at most $\Delta D$.

Finally for endpoints of a graph edge the temporary tree distance is at most $U_0$. On the combinatorial path between their assigned positions each traversed host edge contributes a geometric segment of length at most $U_0$, including possible zero lengths. Along one such segment at most a constant number of ordered bins is crossed, allowing the full orders of the two boundary bins since ordering inside a bin can change. This remains true for points assigned to incident edges at the same junction. There are at most $k$ host edges and all transitions cost at most $\Delta D$. Hence the routed distance is at most $P_*K\le P_* D$ on each original graph edge. The edge bound implies the global expansion bound.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{tree}]
For the witnessing topology and distortion guess, Lemma~\ref{coarse} gives the coarse projections. The local budgets of T.2 and Lemma~\ref{directions} permit the search of Lemma~\ref{adaptive}. By Lemma~\ref{treedensity} the rounded metric has the required density. Lemmas~\ref{balance}--\ref{available} provide the location, separation and private noise needed in Lemma~\ref{treebins}. Lemma~\ref{treeroute} then bounds the distortion by $P_*D$.
The verified computations and rational-bit analysis of L.8 apply, with polynomially many variables for each fixed host. All extra searches, perturbed scores and maximizations above take polynomial resources; one can measure each finished layout directly. Taking the best output over all successful guesses, including the line fallback, proves the theorem.
\end{proof}

\Needspace{10\baselineskip}
\section*{Part H. A fixed connected graph}
\setcounter{section}{0}\setcounter{theorem}{0}
\renewcommand{\theHsection}{H.\arabic{section}}
\renewcommand{\thesection}{H.\arabic{section}}

We prove Theorem~\ref{host}. Write the host as a union of short trees joined by long edges, after the modification in H.1. The proof uses local tree coordinates and compares them across the middle of each long edge.

The issue in extending T is that one cannot use one system of oriented tree cuts around a cycle. We free the short cycles by a continuous fold with bounded multiplicity. The remaining graph has a system of well-separated seams. We recover which graph edges cross these seams up to a change of representatives in narrow collars, using a bounded number of vertex guesses. On the tree of lifted pieces, all nontrivial coordinates of a vertex can be stored on a single finite star. A common lift is needed for the final perturbation argument but not during the iterative construction. We prove that enforcing this consistency at the end costs only a bounded factor on all but a controlled weight of labels.

All metric graphs in intermediate constructions are viewed as unions of real intervals. The final ordering gives a finite subdivision. Write $P_*$ for a polylogarithmic factor as in L, allowing constants depending on the fixed topology.

\section{Simplifying the short cycles}

Set
\[
\begin{gathered}
h=100(1+|V(H_0)|+|E(H_0)|)^2,\quad b=1000(h+1)^4,\\
 \Delta=10^9(b+1)^4,\quad F=10^{50}(h+1)^{50}.
\end{gathered}
\]
The large constants keep the geometric checks separate. We try integers $1\le D\le4n$. As in T.1 this includes $D=O(c)$ with a witness, since one can always use a line layout. Divide a witnessing noncontracting embedding by $D$. Thus graph-edge jumps are at most one, and $d_G(x,y)$ is at most $D$ times the target distance. Interpolate graph edges by shortest target paths. Keep their connected union $S$, with its intrinsic metric. The inverse inequality still holds, since target distances only increase. Apart from the case of a segment within one open edge, handled by L, this union meets each base edge in at most two intervals: each used portion attaches to an endpoint. We can try all such combinatorial types. Unused portions can later be assigned arbitrarily large lengths so they give no shorter paths.

For each edge of $S$ measure the spread in $G$ of the set of original vertices whose images are within one of a point of that edge, including endpoints. Every point of $S$ has such a vertex. There are fewer than $h$ such edges, so for some $l\in\{1,F,\ldots,F^h\}$ every edge has spread either at most $lD$ or greater than $FlD$; call them short and long respectively. We try the choices, not the actual spreads. All graph samples within one of the same connected component of the short-edge subgraph have pairwise distances at most $3hlD$, by chaining through samples at its vertices. Include isolated vertices as components.

\begin{lemma}[Folding short components]\label{folding} We can replace each short component by a tree with stubs while retaining a continuous surjection. After rescaling, the image of each input edge has path length at most one. The preimage of a segment of length at most two inside a new edge can be covered by $O(h)$ old segments of length at most $2(h+1)$ each. At a vertex, allowing such segments on all incident edges, $O(h^2)$ old segments of the same length bound suffice.\end{lemma}
\begin{proof}
Take a minimum total length spanning tree inside each short component. For each discarded short edge of length $a$ from $u$ to $v$, the path in the retained tree between $u,v$ has length at most $ha$, by the exchange property. Cut the discarded edge, keeping a new pendant stub of length $a/2$ at $u$. Map the old interval continuously to the out-and-back excursion along the stub followed by the tree path to $v$, at constant path speed. The speed is between 1 and $h+1$, even for a loop. This changes no retained edge. It is important not simply to collapse an entire short component: its graph diameter is controlled, but its preimage might have many vertices.

Divide all the new lengths by $h+1$ so the interpolated graph map still has path length at most one per graph edge. Call this new map $t$. It covers the new target. Each new edge is covered by pieces of at most $O(h)$ old edges, with inverse slopes at most $h+1$ and at most two traversals per old edge on that piece. In particular a segment of length at most two in one new edge has preimage covered by $O(h)$ old segments of length at most $2(h+1)$, with the same conclusion at a vertex using at most $O(h^2)$ segments over its incident edges. Original vertices on any such old segment can be joined in parameter order at graph cost at most $2(h+1)D$.
\end{proof}

We use the scales
\[
 D_0=10^6 h^2 lD,\qquad J=10^8\Delta D_0 .
 \tag{H1}\label{eq:H1}
\]
The short forests may be given the extra stubs. A path of length at most ten in the scaled target cannot cross an entire long edge: its old length is at least $FlD/D-2$ by the spread condition and inverse inequality. Thus any two original vertices whose $t$-values have distance at most ten are within graph distance $D_0/10$. Indeed they are on one long segment at old separation at most $10(h+1)$ or they are in, or within that old distance of, one short component. Use the preceding bound for that component and the original inverse inequality. This argument also covers points on folded stubs.

\section{Markers and graph tags}

On each long edge choose, in traversal order, five marked positions separated in \emph{graph} distance and far from its ends. The second and fourth will be new degree-two vertices. The other three are the seams, one inside each resulting long edge. Figure~\ref{fold} shows the two operations on the host. We give details of the choices and of their recovery.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small]
\draw (0,0)--(.75,.7)--(1.5,0);
\draw[densely dashed] (0,0)--(1.5,0);
\node[below] at (.75,0) {$a$};
\draw[->] (1.67,-.23)--(2.42,-.23);
\draw (2.7,-.6)--(2.7,0)--(3.45,.7)--(4.2,0);
\node[right] at (2.7,-.42) {$a/2$};
\foreach \x/\lab in {0/u,2.7/u}{
\fill (\x,0) circle (1.6pt) node[above left] {$\lab$};}
\foreach \x in {1.5,4.2} \fill (\x,0) circle (1.6pt) node[above right] {$v$};
\fill (2.7,-.6) circle (1.5pt);
\draw (5.3,0)--(10.7,0);
\foreach \x in {5.3,10.7} \fill (\x,0) circle (1.7pt);
\foreach \x in {7.1,8.9} \draw[fill=white] (\x,0) circle (2.7pt);
\foreach \x in {6.2,8,9.8} \draw[thick] (\x,-.13)--(\x,.13);
\node at (8,.52) {long edge};
\node at (8,-.52) {three seams};
\end{tikzpicture}
\caption{Left, the dashed short edge maps out and back along a stub, then along the retained path from $u$ to $v$. Right, two new vertices (open circles) separate the seams (ticks).}\label{fold}
\end{figure}

Work before the fold and scaling on this long edge. Fix a sample within one of each endpoint. Choose for each position a sample at distance at most one in the original target. The graph distance of this sample to the first endpoint sample starts at zero and somewhere exceeds $FlD/2$ by the spread. On a mesh of step at most one, including a position of such excess and its sample, consecutive distances change by at most $3D$. We may consequently take five successive first passages, separated by at least $10^4J$ in that distance and avoiding within $10^4J$ of both endpoint samples' distance values. For example take five from ten levels spaced by $10^5J$ starting at $10^5J$, excluding those within $2\cdot10^4J$ of the second endpoint value. The constants in \eqref{eq:H1} and the choice of $F$ allow this. The samples then lie on the same open edge since paths from outside it would pass an endpoint. Take their actual image positions as marks, which remain in order. Their graph distances from one another and from the endpoint samples exceed $1000J$. A graph path of length less than $500J$ starting at a mark sample cannot reach a different open edge in its original interpolation: it would pass an endpoint, hence come within $2D$ of its sample. This also gives separation from the marks of every other long edge.

Call the resulting finite target graph $K_0$, with long edges now the three pieces from each originally long edge. It has fewer than $h$ vertices and edges each. Each new long edge has its own interior seam. Cutting at all seams gives tree pieces, with the central short trees called clusters, including the isolated new degree-two vertices. In other words the incidence graph $B_0$ has the clusters as vertices, one edge for each long edge of $K_0$, and no loops or parallel edges. This is why we used three long pieces per original long edge, even for an edge whose endpoints are in the same cluster. Every endpoint of a long edge is far from its seam. The scaled distances along a long edge from the seam to either end exceed ten by the original inverse inequality. All estimates for short target paths above still hold after this subdivision.

If needed, insert a degree-two vertex in a single-edge target. Add auxiliary graph vertices for all vertices of $K_0$ and attach each by one unit edge to a guessed representative as in T.1. Use the marks themselves for the new subdivision vertices, a sample within one before rescaling for previous target vertices, and a sample near a preimage for each stub tip or extra subdivision point. Place each auxiliary vertex at its own target point and interpolate the new edges with length at most one. Write $X,n',d$ for the augmented graph's vertices, size and distance. The bound
\[
 d_H(t_x,t_y)\le 5\quad\Longrightarrow\quad d(x,y)\le D_0
 \tag{H2}\label{eq:H2}
\]
holds on $X$, where $d_H$ now denotes scaled target distance. This follows by moving to the representatives and using the preceding ten-unit bound. The long-edge collar separation estimates, with room to spare, still hold; no auxiliary point is near a seam. All vertices and auxiliary vertices are guessed or added in polynomial time for fixed host, without guessing any real positions.

The collar of a seam with sample $a$ is the graph ball $B_d(a,100D)$. For each seam guess its original sample $a$ and a second original vertex $a^+$ on the positive side (choose the orientation per edge) with graph distance between $1000D$ and $1010D$ from $a$. For $d(x,a)\le100D$, assign a positive sign if $d(x,a^+)<d(a,a^+)$ and a negative sign otherwise.
A tag records the cluster containing the vertex after cutting at the seams. In a seam collar we use the cluster on the assigned side. Flag a graph edge as crossing a given seam, with direction, if both ends are in its $100D$ ball with opposite assigned signs. Unflagged graph edges require their endpoint tags to be equal; a flagged edge prescribes the two adjacent cluster tags in the indicated order. Require auxiliary vertices to have their own cluster tags.

\begin{lemma}[Recovering tags]\label{tags}
For a witnessing guess the assigned signs are correct outside $B_d(a,10D)$ in each collar. The crossing flags admit consistent tags that agree with the witness except possibly inside those smaller balls.
\end{lemma}
\begin{proof}
A positive sample $a^+$ is available by the same mesh argument toward the next marked point or endpoint. For $10D<d(x,a)\le100D$ this is the actual side: graph geodesics among these three vertices stay in the original open edge in their interpolation. A point on the negative side forces the path to $a^+$ to pass the seam, hence come within $D$ of $a$, giving the strict opposite inequality by the triangle inequality. On the positive side the image cannot be past $a^+$, since the path from $a$ to $x$ would come within $D$ of $a^+$. The path from $a$ to $a^+$ therefore passes the position of $x$, coming within $D$ of it and giving the strict indicated inequality.

Propagate the equalities on the graph and check consistency, trying a common tag for the whole graph if no edge is flagged. These tests include the true tags modified by the sign decisions in the $10D$ balls. In fact any actual crossing has its endpoints within $D$ of the seam sample (the only part mapped to this seam is the original long edge); changing any sign in the smaller ball affects only edges with both endpoints in the tested ball. On the rest of the graph the position relative to the cuts specifies a unique cluster. Hence no exponentially many independent side guesses are used.
\end{proof}

\section{The lifted local data}

Unroll $B_0$ to its covering tree: its nodes are the reduced edge walks from one initial node, with immediate reversals cancelled. Replace each node by its short tree and each link by its corresponding long edge. We get a tree $\mathcal T$, not necessarily finite. A star means one short tree together with its incident closed long edges. Each such star uses each base edge at most once. A lift of a graph vertex $x$ is specified by a node over its tag. Unflagged graph edges lift at a common node and flagged edges across the prescribed link. The target point of a lifted vertex lies in the corresponding star. Lifted graph edges have continuous witness paths connecting the specified lifts: away from the collars the paths lie on the uncut piece, and in a collar use the common long edge, with the new sign choices specifying only which of its ends indexes each graph vertex. In particular all the lifted graph paths have the same bounds on lengths of their images as downstairs.

Write $\widehat d$ for graph distance in the lift. The support of a lifted edge $e=uv$ consists of the graph vertices tagged at its incident cluster nodes, a single node for a short edge.

\begin{lemma}[Local lifts]\label{lifts}
For a witnessing guess the following properties hold.
\begin{enumerate}
\item Two lifts with target points at distance at most five in $\mathcal T$ have $\widehat d\le D_0$. Each graph ball of radius $1000\Delta D_0$ meets flags of at most one seam and lifts consistently. If two tags occur, its image lies inside a single long edge, far from its ends.
\item Each point of $e$ lies within target distance one of a lifted graph vertex in its support. The endpoints are connected in the lifted graph.
\item A shortest lifted graph path $P_e$ from $u$ to $v$ stays in the support. Distances from supported vertices to the endpoints can be computed within two additional links.
\end{enumerate}
\end{lemma}
\begin{proof}
(1) A shortest graph path downstairs has length at most $D_0$ by \eqref{eq:H2}. Its image together with the projected target connector of length at most five cannot visit two distinct seams: each visited seam has sample within $O(D_0)$ of the graph path by \eqref{eq:H2}, using an endpoint of the connector or a graph-edge endpoint. The samples are separated by more than $500J$. A closed walk using only
the seam of $\ell$ projects to a closed walk in $B_0$ using at most
the link $\ell$. The endpoints of this link are distinct clusters, so
successive reversals reduce the projected walk to the empty walk.
The original walk therefore lifts closed. Thus the short graph path ends at the required lift. The same separation shows that any graph ball of radius $1000\Delta D_0$ meets flags of at most one seam, and all its vertices can be lifted consistently: a closed walk there uses at most that link type. If there are two tags in such a ball, the whole ball is in the interior collar of one long edge, far from both ends. Indeed it lies within $2001\Delta D_0+100D$ in graph distance of a seam sample, so all its images remain in the original open edge, also far from the inserted subdivision marks.

(2) The interpolated image covers the edge, and each graph-edge interpolation has length at most one. In the interior of the edge away from its endpoints this gives a sample in the proper piece or in the seam collar. Within one of an endpoint one may use the endpoint itself. Equivalently choose successive samples along the edge at mesh at most one with the indicated lifts. By Lemma~\ref{lifts}(1) each successive pair, including the end vertices, can be joined in the lifted graph. Hence $u,v$ are connected, and likewise every vertex of a star to its center tree, by sampling from its position toward an endpoint in that tree. These constructions stay within one additional cluster step of that star, since a graph path of length $\le D_0$ can use flags of at most one seam type.

(3) The path $P_e$ cannot visit a graph vertex near a foreign seam (one not on $e$) on the way. Indeed an excursion in the target tree from the segment $e$ to that seam collar and back passes its attachment vertex twice, and the bracketing graph vertices are within one in target distance of the same lifted vertex. Their shortest-path separation is at most $D_0$ by Lemma~\ref{lifts}(1). Yet reaching the collar from the attachment vertex requires much more than $D_0$: the endpoint and seam representatives have graph separation greater than $500J$ and one-unit witnesses near each endpoint are within $D_0$ of it. This argument applies already to visits within $2002\Delta D_0+100D$ graph distance of the foreign seam sample, by the same collar separation. In particular one cannot leave the support by a flagged edge. More generally to compute distances from a supported vertex to the two endpoints it suffices to use the support and all nodes up to two links beyond it. Indeed the tree segment from the given position to either endpoint lies in an incident star of an endpoint cluster. Any visit outside the two-step enlargement would cross a further seam, giving the same prohibited excursion from that segment. This proves the required finite computation by breadth-first search, even if the full lift is infinite.

The attachment in an excursion to a seam on another edge is a vertex on the tree segment, not a point on the seam. If travel to that seam uses several edges, it already passes one of that seam's own endpoints on the way out and back. The same proof uses these two endpoint passages. A flag is always within $100D$ of its seam sample, so excursions in the \emph{tag graph} imply the tested proximity even if the actual interpolated image stops short of crossing the cut.
\end{proof}

Use \eqref{eq:T2} with these computed distances and $D_0$ replacing $D$. These functions are needed only on the support, where they are ordinary finite arrays on base vertices; write $X_e$ for this domain. Off the support in the lift extend $\rho_e,R_e$ by the endpoint values on the respective side of the edge.

\begin{lemma}[Lifted projections]\label{liftproj}
For a witnessing guess the following properties hold.
\begin{enumerate}
\item The projection of a lifted witness point to $e$ is at the appropriate endpoint off the support. On the support the order and side rules of T.1 hold. In particular an endpoint projection forces $\rho_e$ within $5D_0$ of that endpoint. For $e=uv$ oriented from the cluster of a supported point $x$ along a long edge, one also has
\[
 m_e-\rho_e(x)>100\Delta D_0,\qquad m_e>500\Delta D_0.
 \tag{H3}\label{eq:H3}
\]
For a short edge $m_e\le D_0$.
\item For every pair of graph lifts, let the connecting chart consist of the stars of all nodes on the intervening reduced link path. For a pair with chart of at most $b$ edges,
\[
 d(x,y)\le50 bD_0+\sum_{e\text{ in chart}}
             |\rho_e(\widehat x)-\rho_e(\widehat y)|.
 \tag{H4}\label{eq:H4}
\]
Every graph vertex is within $5D_0$ of the projection of some $P_e$.
\item The side rules also hold on every connecting chart: if $\rho_e(x)>10D_0$ measured from $u$, the coordinates on every edge of its $u$-side are the endpoint values toward $u$. For $R_g$ this is literal equality, for $\rho_g$ it means within $5D_0$ of that endpoint. The analogous statement holds for reversed orientations. For vertices in a ball meeting two tags as in Lemma~\ref{lifts}(1), the long edge joining the two tags is the only possible nonconstant projection, and both ends of this edge have $\rho$-distance greater than $100\Delta D_0$ from all the ball vertices.
\end{enumerate}
\end{lemma}
\begin{proof}
(1) A shortest lifted graph path meeting a target position has a graph vertex within $D_0$ of its corresponding lifted graph vertex, by Lemma~\ref{lifts}(1). The proof of T.1 therefore works with its $5D_0$ allowance. To see \eqref{eq:H3}, observe that $v$ is beyond the seam and the seam is far from both endpoint samples. If the projection is interior, the lifted position is on $e$ and is within $5D_0$ in graph distance of $P_e$ by Lemma~\ref{lifts}(1), so $m_e-\rho_e(x)$ is at least $\widehat d(x,v)-10D_0$. Any path to $v$ must pass the seam (coming within $D_0$ of its sample) unless $x$ is already in the sign-modified collar, in which case the sample itself is near $x$. In either case the separation suffices. The endpoint alternative uses the $u$-side value. A short edge has $m_e\le D_0$ by the bound on its short component: the representatives can be joined by a short graph path, which lifts within the cluster since the cluster is far from all seams.

(2) Apply the coarse path estimate \eqref{eq:T3}, splitting the target path at its intervening vertices and using the $P_e$'s. In particular every graph vertex is within $5D_0$ of the projection of some $P_e$.

(3) Apply the side rules on each edge of the chart. The two-tag assertion follows by the interior argument for \eqref{eq:H3} at both ends. In particular on a lifted graph edge all the nonconstant projections are in the common support and there are at most $h$.
\end{proof}

The data concerning distances, order of coarse indices, coverage, constant side values of $R_g$, and the tag and ball conditions are checked where used. No test of the true $t$ is required. Details on unsuccessful guesses are in H.9.

\section{Finite metrics from local coordinates}

A sheet is a chosen lift of a tag together with its incident edges. Consider a family of pseudometrics $\eta_e$ on $X_e$, the same at each translate. On a connecting chart evaluate each metric by substituting the corresponding endpoint for a vertex off its support. On the lift sum these distances over the edges of the chart; all further edges contribute zero. This is a pseudometric since each summand on the full tree of lifts is the pullback under the endpoint substitution. It is invariant under cover translations. Minimize over lifts of one endpoint with the other fixed to get a pseudometric on $X$, denoted $\mathcal Q(\eta)$. To concatenate two minimizing paths, first align the lifts of the intermediate tag. If these copies are represented by reduced walks $w_1,w_2$ from the root, prefixing by $w_1w_2^{-1}$ and reducing sends the second to the first. This deck transformation preserves every edge label and hence every summand. The triangle inequality upstairs followed by minimization gives the triangle inequality downstairs.

\begin{lemma}[Chart cutoff]\label{cutoff} Only reduced link paths of length at most $4h+10$ need be considered. This remains true for a maximum of finitely many such sums.\end{lemma}
\begin{proof} Keeping the first and last links, if two interior links have the same directed base label, remove the portion between their occurrences, identifying those links. The new reduced path has the same end stars and the same transitions at the splice. On each internal node of the path, short-tree contributions depend just on the entering and leaving links; long edges strictly between the end stars contribute their full endpoint distances, and off-path long edges there contribute zero. Thus no coordinate sum increases. Repeat until no directed interior label repeats. The same reduction works simultaneously for any number of such sums and their maximum. In particular the charts used have at most $b$ edges and for fixed host their base types can all be enumerated. For paths of zero or one link count each chart edge just once.
\end{proof}

Take labels as in T.2 in the augmented graph, using the projected geodesics with the anchor spacing of T.2 at unit $D_0$, and balls of radius $100\Delta D_0$. We use the list of L.1, with $W$ its stretch bound. For any graph ball of radius $300\Delta D_0$, the number of these anchors in it is at most $100 b\Delta$: on each path and for each of its at most two tags, two such anchors have lifted distance at most $600\Delta D_0$. Indeed a shortest graph path between them uses at most one seam type by separation, so has equal starting and ending tag in the same sheet. Use the geodesic spacing and sum. In particular each vertex is a label vertex with total weight between 1 and $Q=100b\Delta$. Each auxiliary vertex is checked to have its own intended tag. A label $a$ has its forest descendant set $F_a$ and weight $p_a$ as in T. Lift each ball consistently as in Lemma~\ref{lifts}(1). If it meets two tags, only its joining edge has a varying coordinate. Otherwise all varying coordinates belong to the one star. Thus in each lifted ball at most \emph{one copy of any one base edge} can have a varying coordinate. For any such edge $e$, the whole ball projects into $X_e$. The $\rho_e$ span on it is at most $200\Delta D_0$ by the paths through its center.

In the witness, every target point is in the interpolated images of descendant trees of total weight at most
\[
 K/(100 b),\qquad K=10^{14}(b+1)^8\Delta^2 W D_0 .
\]
This is the path-union bound of T.2. For the details, take the vertices mapping within one of the chosen point. They have graph diameter $\le D_0$ by \eqref{eq:H2}, so contributing anchors are in a ball of radius $300\Delta D_0$. In each anchor ball these vertices can be joined to the anchor at cost at most $10^5(b+1)^2\Delta D_0$: the unit target ball is covered by at most $O(h)$ edge segments of length at most two (one at each end and possibly a central interval). Each such segment pulls back to at most $O(h^2)$ original segments by Lemma~\ref{folding}; explicitly one may take $4h^2$ per segment, splitting off endpoints. Connect in order on each original segment and add one connection per group and per auxiliary vertex to the anchor. The tree list then bounds the expected union of paths to these fixed terminals as in T.2. Any contributing descendant contains one of them by interpolation. The same bound works for total label-vertex weight within target distance one.

\section{Clock rounding and the cost of changing lifts}

Our aim is to retain the density bound \eqref{eq:T5} when different scales choose different lifts. We first round with separate choices and then show how to require a common lift. A tested chart is one of the finite types in Lemma~\ref{cutoff}. A paired graph edge has the two lifts prescribed by its tags and crossing flag. We first specify the global budgets for Proposition~\ref{transfer}, then the directional profiles and their quotient. The unit is $D_0$, the edge bound is $b$ and $C_0=10^6\Delta$.

The base pseudometrics $\sigma_j$ and $\chi_{j;i,y}$ live on $X$ as in T. In the witness use capped scaled distance in the finite metric graph $K_0$, and for $\chi$ collapse the complement of the specified open ball before scaling and capping. The first-failure proof of \eqref{eq:L6} still applies: radial distance capped at the smaller scale is constant on each earlier collapsed set. The base volume and diameter budgets of \eqref{eq:L2}, \eqref{eq:L4} follow by the preceding load estimate. Specifically, a ball of radius $2s_i$ has length at most $12h s_i$ and is covered by $O(h s_i)$ unit balls, by the edge-segment description. The total length of $K_0$ is at most $(n')^2\le s_0$ since it is covered by the graph-edge images. The interpolated image of each $F_a$ is connected, so its diameter after collapse is bounded by its length inside the open ball: join by a simple path inside that finite union of arcs. Integrate the load estimate.

Use one directional pseudometric $\sigma_{j,e}$ per edge on $X_e$. Require it to be bounded by one and by $1/s_j$ on paired graph edges in that support. Require, for every pair and every reduced path up to the cutoff in H.4,
\[
 \sigma_j(x,y)\le
       \sum_{e\text{ in chart}}\sigma_{j,e}(\widehat x,\widehat y)
 \tag{H5}\label{eq:H5}
\]
with endpoint substitution as above. We do \emph{not} require $\sigma_{j,e}\le\sigma_j$. The witness uses capped scaled distance of the projected coordinates in the lifted tree for this edge. The lifted tree distance dominates the base distance, proving \eqref{eq:H5}. Use the endpoint and side equalities of T.2 throughout these charts, with the same substitution convention. In particular when the coarse projection on $e$ is more than $10D_0$ from $u$, every $\sigma_{j,g}$-distance to the endpoint toward $u$ on the $u$-side is zero. The analogous $R_g$ equalities are checked. Use the order inequalities and signed profiles of T on $X_e$, with the anchors of $P_e$; take oscillations on $F_a\cap X_e$ in the budget, with empty or single intersections costing zero. These projected intervals are covered along the corresponding target edge by the interpolated label images, proving the budget in the witness. This follows by lifting the entire ball as in H.4; in a two-tag ball all other projections are constant.

For each edge individually form the two nets and deleted-threshold profiles of T.3. Write $\eta_{j,e}$ for the pseudometric on $X_e$ given by the maximum of the individual absolute profile differences and the two normalized sum differences on this edge. For the additional localization and metric at level $j$ in L.5 use $\pi_j=\mathcal Q(\eta_j)/b$. This normalization keeps graph-edge jumps at most one. Indeed the actual one-step lifts use at most $b$ coordinates with individual jumps at most one. In the two-tag case on a paired edge, the forced side conditions and the large seam gaps make all but the joining edge constant.

To account for this division use the following specific parameters:
\[
\begin{gathered}
\alpha=1/(100M),\quad \lambda=\alpha/(10^5 b),\quad v_j=s_j\lambda/(1000 b^2),\\
 u_j=v_j/(100M), \quad p_j=u_j/(8M),\quad q_j=v_j/(8M),\quad \theta=\lambda/(1000 b^2 M).
\end{gathered}
\]
The fine and coarse net parameters are $\lambda/(10b)$ and $1000\lambda$. The ratios required in L.5 hold since $M=4096(b+1)^2\lceil\log_2(2n')\rceil$. The label diameter and spacing checks above give the net estimates of Lemma~\ref{directions} within each $X_e$. For Proposition~\ref{transfer}, substitution gives $u_j=s_j\theta/100$, $q_j\ge u_j$ and $p_{j-1}=\mathcal B u_j/(8M)\ge\max\{u_j+s_j,q_j\}$. All the indicated ratios and reciprocals are polynomial in $M,b$, and $(N+1)\alpha<1/8$. The bounded anchor overlap in H.4 gives total label weight $O_{H_0}(n')$.

Use a suppression set $Z_j$ consisting of $z$ for which there exist a vertex $w$ and a reduced path from the tag of $z$ to the tag of $w$, up to the H.4 cutoff, with
\[
 \sum_e\sigma_{j,e}(\widehat z,\widehat w)\le\lambda ,
 \qquad
 \text{either }w\text{ is auxiliary or some }
 |\rho_e(\widehat z)-\rho_e(\widehat w)|\ge10^4D_0 .
 \tag{H6}\label{eq:H6}
\]
In particular $\sigma_j(z,y)\ge\alpha/2$ for such a $z$ implies $\pi_j(z,y)\ge4v_j$. To check this, fix a lift of $z$. On \emph{each} comparison path to $y$, \eqref{eq:H5} gives a lifted edge $g$ with directional distance at least $\alpha/(2b)$. If $g$ is not active at $\widehat z$, that projection of $\widehat z$ is an endpoint. Otherwise $g$ belongs to the star of $\widehat z$ and is also available on the path in \eqref{eq:H6}, with the same copy at the start. On that path, as in T.3, $\widehat z$ is within $\lambda$ in the $g$-metric of an endpoint, except possibly if $g$ itself has the large gap. In the latter case take two intermediate anchors near the quarter positions. If a point is off the support use the corresponding actual endpoint in all these comparisons. One anchor has $\rho_g$ gap at least $1000D_0$ from the projected $y$ and is within $\lambda$ of the projected $z$ in $\sigma_{j,g}$. Thus the same coarse profile comparison as in T.3 gives the claimed separation even after dividing by $b$. This verifies \eqref{eq:L11} and hence \eqref{eq:L12}, without a comparison of an individual lift with small base distance.

\subsection*{Quotient profiles in the density proof}

Fix an edge and net at one level, with parameter $\epsilon$. Write $\gamma$ for the sum of the individual $\beta$'s divided by $C_0$, translated to be zero at the first endpoint, and $P$ for its value at the other endpoint. These are its minimum and maximum. If $P=0$, all profiles in the net are constant. Otherwise mark a label exceptional if
\[
 \operatorname{osc}_{F_a\cap X_e}\gamma>P/2.
\]
\begin{lemma}[Exceptional labels]\label{exceptional}
The exceptional labels for a given net have total weight at most $200K/\epsilon$. Over all nets, levels and edges their union has weight at most $P_*K$.
\end{lemma}
\begin{proof}
Integrate the retained-level bound for each $\beta$ over its \emph{actual} range, and sum: the weighted sum of the displayed oscillations is at most $(100K/\epsilon)P$. Thus the weight exceptional for any net, level or edge is at most $P_*K$ in total.
\end{proof}

\begin{lemma}[Quotient profiles]\label{quotient}
For $x,y\in X_e$ with $|\gamma(x)-\gamma(y)|\le P/2$, every individual profile in this net satisfies
\[
 |\beta(x)-\beta(y)|\le 2 C_0 b\,\pi_j(x,y).
 \tag{H7}\label{eq:H7}
\]
The same inequality holds for $\gamma$. For $P>0$ the distance modulo $P$ between the two $\gamma$-values is at most $b\,\pi_j(x,y)$ without the restriction on the difference.
\end{lemma}
\begin{proof}
Take a minimizing path. If the active copies of $e$ at the two ends coincide, the corresponding term of the sum compares directly. Otherwise there are two contributions, comparing each point to an endpoint. If these endpoints have the same base name, use the triangle inequality. For different endpoints these contributions sum to at least $P-|\gamma(x)-\gamma(y)|\ge P/2$, and each individual range is at most $C_0 P$. Without any hypothesis on $|\gamma(x)-\gamma(y)|$, the same comparison shows that the distance between the values \emph{modulo $P$} is at most $b\,\pi_j(x,y)$.
\end{proof}

Let $\delta'$ be the rounded metric of L.5 before radial enlargement.
\begin{lemma}[Density before enlargement]\label{pre}
The metric $\delta'$ satisfies \eqref{eq:L13} with the current labels and load budget.
\end{lemma}
\begin{proof}
The global budgets and prefix tests in H.5 supply \eqref{eq:L2}, \eqref{eq:L4} and \eqref{eq:L6} of Part L with the present load constant. The quotient $\pi_j$ has unit edge jumps by the paired lifts and satisfies the suppression implication by \eqref{eq:H6}. In \eqref{eq:L10} its distance to the complement of the cell is therefore a valid taper. A bump that first realizes the diameter cannot owe its oscillation to that taper or the preceding carrier distance alone. Proposition~\ref{transfer} gives the bump bound. It remains to verify the profile charge in that proposition. In the profile case at the first witnessing level, use the actual common ball lift. Its varying edge copies are distinct base edges, at most $b$; hence $\pi_j$-diameter at least $R$ implies an individual profile oscillation at least $R$ on some $F_a\cap X_e$, using the $C_0$ bound on varying summands. Lemma~\ref{exceptional} accounts for the exceptional labels since $t\ge R$. On the set $S=B_{\delta'}(x,3t)\cap X_e$ the $\gamma$-values lie within circular distance $6bt$ of any one of them. In $[0,P]$ split this circular neighborhood into a bounded number of intervals of length at most $P/2$ and $O(bt)$. By \eqref{eq:H7}, on each part the oscillation of every individual profile in this net is at most $O(C_0bt)$. The count \eqref{eq:L8} on that part uses only the normalized sum for \emph{this net} and the ordered extreme $\rho_e$ values, so at most $O_H(1+t/(s_j\epsilon))$ profiles vary there. To see that a charged oscillation is covered, either $P\le 100bt$, in which case the full net ranges are at most $100 C_0 bt$ and \eqref{eq:L8} applies to all of $S$ using this sum, or $P>100bt$. In the latter case use the uncut linear components of the circular neighborhood in $[0,P]$: different components have mutual separation greater than $P/2$, so a nonexceptional label cannot meet both. Integrating retained loads on each part as in L.6 gives $P_*Kt/R$. This proves the density estimate for $\delta'$.
\end{proof}

\subsection*{Coherent final metric}

For a reduced path $\mathcal R$ between lifted points set
\[
 d_{\mathcal R}=\max\left\{
  \max_j \frac1b\sum_e\eta_{j,e}(\widehat x,\widehat y),\
  \frac1b\sum_e |R_e(\widehat x)-R_e(\widehat y)|
 \right\}.
\]
In these and subsequent formulas sums in a chart count lifted copies. Set $\delta(x,y)$ equal to the maximum of $\delta'(x,y)$ and $\min_{\mathcal R}d_{\mathcal R}$. This last minimum is taken \emph{after} the maximum.

\begin{lemma}[Density for a cyclic host]\label{cyclic}
The final pseudometric satisfies $\delta\le d$. With $h_a=\max\{1,\operatorname{diam}_\delta F_a\}$ we have
\[
 \sum_{\substack{z_a\in B_\delta(x,t)\\ R\le h_a<2R}}p_a\le P_*Kt/R
 \qquad(1\le R\le n'\text{ dyadic},\ t\ge R).
\]
\end{lemma}
\begin{proof}
The minimum is a quotient pseudometric by the deck-translation argument preceding Lemma~\ref{cutoff}. That lemma reduces the minimum to finitely many paths. The actual edge lifts give $\delta\le d$.

For a nonexceptional label use its common ball lift. By \eqref{eq:H7} each profile difference on this lift is bounded by $2C_0 b\,\operatorname{diam}_{\delta'}F_a$, including all levels simultaneously; the radial differences are bounded by $200\Delta$. Consequently
\[
 h_a=\max(1,\operatorname{diam}_\delta F_a)
  \le (2C_0b+200\Delta)\max(1,\operatorname{diam}_{\delta'}F_a).
\]
Enlarging the metric only shrinks the tested balls. Summing the dyadic bounds of Lemma~\ref{pre} for diameter classes between $R/(2C_0b+200\Delta)$ and $2R$ proves \eqref{eq:T5} for $\delta$, using the total ball-weight bound for the lowest classes and adding the exceptional weight from Lemma~\ref{exceptional}. The standard convention is to take dyadic $R$ and classes half open, so the earlier scales needed do not exceed $R$ when $h_a<2R$.\end{proof}

\section{Star reconstruction}

We now reconstruct a location separately on each star, and compare the two reconstructions at every seam. Denote an edge score by $B_e$ to distinguish it from the incidence graph. Set
\[
 \tau=10 C_0 M,\qquad
 B_e(x)=\tau  R_e(x)+\sum_{j,\ \beta\text{ on }e}(\beta(x)-\beta(u)),
 \qquad L_e=B_e(v)
\]
on $X_e$ for the orientation $e=uv$, using the reversed score $L_e-B_e$ in the reverse direction. Extend by endpoints on the lift. On any one chart realizing the \emph{coherent} minimum for $\delta$, each score difference is at most $2b\tau \delta(x,y)$ by its normalized sums.
Indeed $d_{\mathcal R}$ takes the maximum over levels. Summing
the two normalized contributions over $N+1<M$ levels costs at most
$2C_0M b\delta(x,y)$, which the factor $\tau$ absorbs.
On the actual lifted graph edges the bound is $2\tau$, even if this is not the minimizing chart.

\begin{lemma}[Separation on a chart]\label{chartsep}
For any tested chart, if either point is auxiliary or there is a projected gap $|\rho_e(\widehat x)-\rho_e(\widehat y)|\ge10^4D_0$, then
\[
 \delta(x,y)\le\max_f |B_f(\widehat x)-B_f(\widehat y)|.
 \tag{H8}\label{eq:H8}
\]
\end{lemma}
\begin{proof}

This is \eqref{eq:T6} for this particular lift. On the large-gap edge use the order; on all other edges one of the two points has the endpoint values by the side conditions. This also holds on all edges for an auxiliary point. Hence on each edge all terms change with the same weak sign, which dominates $d_{\mathcal R}$ since there are at most $b$ edges and we divide the sums by $b$. A nonzero localized bump difference requires the sum in \eqref{eq:H6} to exceed $\lambda$ (all auxiliary vertices themselves are suppressed). The fine-net argument then dominates the difference as in T.4.
\end{proof}

For each base edge $g$ forbid all vertices outside $X_g$, all auxiliary vertices, and all vertices $y$ in its support satisfying the following test. In the star of the tag of $y$, with its unique copy of $g$, some \emph{other} long edge $e=uv$, oriented with $g$ on the $u$-side, has $\rho_e(y)\ge10^4D_0$. Denote this set of forbidden vertices by $Y_g$. Form $\psi_g$ as in \eqref{eq:T8}, with the final $\delta$, the same $\mathcal N $ partitions and independent coefficients for each base edge. It vanishes on $Y_g$ and is $\mathcal N $-Lipschitz for $\delta$. Use its value on the unique active copy of $g$ at an input lift, and zero on all inactive copies. We do not assume the lifted differences of these noises equal the base differences at points using \emph{different} copies.

Let
\[
 A=1000 b^2 \mathcal N ,\quad U_0=10 b^2 A \tau,\qquad
 a_g(x)=A B_g(x)+\psi_g(x)
\]
in one fixed orientation, with nominal lengths $\ell_g=A L_g$ and reverse scores $\ell_g-a_g$. Orient edges incident to genuine leaves toward the leaf. Only genuine terminal edges are extended in the actual output geometry of this step, as in T.5: choose their lengths $100b(1+\max_g\ell_g+\mathcal N n')$. We may retain degree-two vertices, with at least one internal vertex. Internal zero lengths are allowed in this temporary geometry only.

For an input point $x$ reconstruct a location $g(x)$ in the star of its tag by \eqref{eq:T9}, using a temporary extension also at every artificial leaf where this star was truncated. Here and below orient each calculation toward the relevant end of a path, negating the noise under reversal. Equivalently use \eqref{eq:T10}, the clipped difference of the two maxima of outward path sums from an internal vertex. These descriptions are identical by T.5. A one-edge chart simply balances the two exterior leaves: along the edge from $u$ to $v$ the unclipped position is $a_e(x)$; if either end is artificially prolonged backwards one shifts the origin by the length of that prolongation. This is also obtained by inserting a degree-two point and using the same two-leaf formula.

We verify that the point actually lies in the unprolonged part at all artificial ends, and that reconstruction is compatible with enlarging the chart. For a long edge $e=uv$ incident at $u$ to the tag of $x$ we have $m_e-\rho_e(x)>100\Delta D_0$. In an enlarged tree chart, the component beyond $v$ has zero scores directed away from $v$ at $x$. Moreover for any long edge on any chart and any point with $\rho_e(y)\ge10^4D_0$ from $u$, the $u$-side has zero outward scores away from $u$ at that point. Indeed any active edge there, distinct from $e$, is forbidden by $e$ in the active star, or is inactive because the tag is farther beyond $e$. The deterministic endpoint rule applies as well. The reverse statement holds for a large gap from $v$.

\begin{lemma}[Star gaps]\label{star}
Take either a single star or two adjacent stars. In the two-star calculation the long edge under consideration must be the joining edge, with one point at each incident tag. Suppose $\rho_e(y)-\rho_e(x)\ge10^4D_0$ on a long edge $e=uv$ of the chart. Let $P$ be the maximum $B_f(x)$ on the $u$-side oriented away from $u$, and $Q'$ the analogous maximum at $y$ beyond $v$, using zero for an empty side. Put $s=B_e(y)-B_e(x)\ge0$.
For the unclipped coordinate $Z_e$ in \eqref{eq:T10} we have
\[
 Z_e(y)-Z_e(x)
 \ge A(s+P+Q')-(2b+1)\mathcal N \delta(x,y)
 \ge (A/2)(s+P+Q').
 \tag{H9}\label{eq:H9}
\]
The gap after clipping is at least $As/2$. For a supported point $y$, measured from an internal $u$,
\[
 \rho_e(y)\ge10^4D_0
 \quad\Longrightarrow\quad
 \operatorname{proj}_e g(y)\ge(A/2) B_e(y)>0 .
 \tag{H10}\label{eq:H10}
\]

The following conclusions hold without the gap assumption on $x,y$. Every auxiliary vertex reconstructs at its nominal vertex. Enlarging the chart at its artificial ends leaves the reconstructed positions unchanged. The images of the ends of every graph edge, including an auxiliary edge, are joined by a path of length at most $U_0$ in their common star if unflagged, or on the joining link if flagged. In the flagged case both positions are interior to that link and given by the single-edge formula.
\end{lemma}
\begin{proof}
By \eqref{eq:H8},
\[
 \delta(x,y)\le\max(P,Q',s).
\]
For the outward scores an active noise on the $u$-side at $x$ is bounded by $\mathcal N \delta(x,y)$: the same noise at $y$ is zero by the forbidden-set rule or because $y$ is outside its base support. Indeed within one star each edge is a different base edge, and two adjacent stars have only the joining edge in common among their base edges since $B_0$ has no parallel links. The same holds for the other side by reversing roles. The noise of $e$ itself is evaluated on the common active copy; for an auxiliary comparison all noises at the auxiliary vertex are zero.

On each competing side one can extend a maximizing score edge to a leaf and lose at most $b\mathcal N\delta$ from noises. Subtraction gives \eqref{eq:H9}. This uses path sums starting at the relevant endpoint, with zero additional sum if that end is a leaf. On a star ending artificially at $v$ the same calculation with the auxiliary vertex $v$ is valid: all its perturbations vanish, and the scores are its nominal endpoint scores. There is no need for it to be tagged at $u$. Likewise if a star is the single edge, measure the unclipped coordinate from the nominal endpoint.

In particular compare $x$ to $v$. Before clipping the $e$-coordinate of $x$ is at most $\ell_e-(A/2)(L_e-B_e(x))$, strictly below $\ell_e$ by \eqref{eq:H3}. No artificial prolongation is used. If the tag is a singleton leaf, only its \emph{genuine} terminal extension can be used. Adding further branches at artificial ends cannot alter the result: outward scores there are zero, so the maxima in \eqref{eq:T10} on old edges are unchanged, and the point was strictly short of the added parts. This proves compatibility. At every auxiliary vertex the result is its nominal vertex, as in T.5.

By comparing to each endpoint, the projection gap in \eqref{eq:H9} after clipping is at least $As/2$, just as in T.6. Comparing with $u$ gives \eqref{eq:H10}.

For $y$ outside the support beyond $v$, its projection is the far endpoint instead. On a long edge with a true terminal end, comparisons can always be oriented from the other end; projection beyond the nominal leaf only increases the gap across the edge.

In particular, on a flagged graph edge crossing a seam, both ends reconstruct in the interior of its single long edge. Both are far in coarse coordinates from either end, so every competing score is zero and their positions along it equal its perturbed score. For an unflagged graph edge both points use one star. On that star the coordinate formula bounds each projection difference by $(2b+1)(2A\tau+\mathcal N)$, since each outward path uses at most $b$ scores and each score changes by at most $2A\tau+\mathcal N$ along a graph edge. Summing over at most $b$ edges bounds the tree path length by $U_0$. On a flagged edge the single score gives the same bound directly. These estimates include auxiliary edges.
\end{proof}

\section{Locality and private coefficients}

\begin{lemma}[Locality]\label{locality}
Write $d_*$ for distance in the temporary base metric graph. Then
\[
 d_*(g(x),g(y))\le100U_0\quad\Longrightarrow\quad d(x,y)\le\Delta D_0.
 \tag{H11}\label{eq:H11}
\]
\end{lemma}
\begin{proof}

Every long edge has nominal length greater than $1000U_0$ by \eqref{eq:H3} and the radial term. The reconstructed location of a point tagged at one star stays more than $100U_0$ from the far end along each of its long edges: by \eqref{eq:H3}, \eqref{eq:H9} and endpoint comparison, if on that edge the remaining nominal length is at least $(A/2)\tau(100\Delta-20)$. If not on the edge the whole length intervenes along that route. Thus a path of length at most $100U_0$ between two such outputs cannot connect nonadjacent distinct tags. For equal tags it can be taken within the single star; for different tags it must run along their common long edge, as exiting through another node would require reaching the far end in one of the stars or traversing a full long edge. Here an isolated degree-two cluster counts as a node, and a genuine terminal extension offers no further shortcut. The absence of parallel links is used in this description.

Choose the corresponding chart. By \eqref{eq:H4}, if $d(x,y)>\Delta D_0$ then some edge has $\rho$ gap greater than $10^8 b^3D_0$. It is long. For a single star \eqref{eq:H9} and the radial term give a projected gap greater than $100U_0$, impossible. For adjacent tags, both outputs must lie on the joining edge: if either lies off it, the other stays more than $100U_0$ away from the joining leaf at that end, contradicting the assumed short path. The same reasoning applies if this is the large-gap edge. Any other long edge in the chart is incident to one end cluster and has both outputs projecting to its near endpoint. The coarse position of the point outside that star on this edge is set to the near endpoint; hence a large gap would contradict \eqref{eq:H10} for the point inside that star. This proves \eqref{eq:H11}.
\end{proof}

\begin{lemma}[Private coefficients]\label{private}
Suppose $g(x)$ belongs to an edge $g_0$ of its star (including endpoints, in the chosen combinatorial representation). Then
\[
 \delta(x,Y_{g_0})\ge \delta(x,V(K_0))/C_2,\qquad
 C_2=100 b^2(1+\tau).
 \tag{H12}\label{eq:H12}
\]
\end{lemma}
\begin{proof}

Here $V(K_0)$ means the auxiliary vertices. Take a nonauxiliary $y\in Y_{g_0}$ and choose a path realizing the coherent final minimum of H.5. Along this path all differences of lifted scores $B_f$ are bounded by $2b\tau \delta(x,y)$.

There exists a long edge $e=uv$ separating the chosen copy of $g_0$ from $y$ in the following sense: $g_0$ lies on its $u$-side and $\rho_e(y)\ge10^4D_0$. If the tag of the chosen lift of $y$ is incident to this copy of $g_0$ (or contains it for a short edge), use its forbidden-set test. Otherwise take the first link of the route to $y$ leaving this copy's incident node or nodes. Its far side contains the tag of $y$ and \eqref{eq:H3} or endpoint substitution gives the bound. In both cases $u$ is internal, its tag occurs on the route, and all $u$-side scores at $y$ equal the endpoint values toward $u$. Thus each $u$-side $B_f(x)$ measured away from $u$ is at most $2b\tau \delta(x,y)$.

The $e$-projection of $g(x)$ is zero. If $e$ is inactive at $x$ its $B_e(x)$ is the near endpoint zero; the other side has only endpoint values. Otherwise \eqref{eq:H10} gives $\rho_e(x)<10^4D_0$, so all scores beyond $v$ at $x$ are again their endpoint values, with zero noises by the reverse forbidden-set test. Apply the difference-of-maxima formula at $x$: since the $e$-projection is zero the unclipped score is nonpositive. The competing paths on the $u$-side have at most $b$ edges, with noise terms of magnitude at most $\mathcal N \delta(x,u)$ because every perturbation vanishes on every auxiliary vertex. Thus
\[
 A B_e(x)\le 2A b^2 \tau \delta(x,y)+(b+1)\mathcal N \delta(x,u).
\]
The same bound trivially holds in the inactive case. Apply \eqref{eq:H8} on the prefix from $x$ to $u$. All coordinates beyond $v$ agree with their endpoint values at $u$, and all other differences have just been bounded. Absorb $(b+1)\mathcal N /A<1/2$ to get \eqref{eq:H12}. In particular this argument does not compare perturbations belonging to different copies of a base edge on a long route.
\end{proof}

\begin{lemma}[Cyclic bin weights]\label{cycbins}
With bounded expected repetitions we can choose the perturbations so that every width-$R$ bin of each edge receives weight at most $P_*K$ from labels of class $R\le h_a<2R$, simultaneously for all dyadic $1\le R\le n'$.
\end{lemma}
\begin{proof}
For every reconstructed point choose a balancing leaf pair in its finite star and an edge on that path containing the point, as in the proof of Lemma~\ref{treebins}. Artificial ends are not used for the location. The set of possible assignments, including the tag, is bounded in terms of $H_0$. For a fixed assignment the distance from a fixed endpoint on the assigned edge is \emph{affine} in the scores on that path, using the balance equation from \eqref{eq:T9}, including at branch points. Its own edge perturbation has coefficient $+1$ or $-1$, since that base edge occurs just once and separates the two leaves. For a single-edge star this is immediate from the unclipped position, which is interior to the extended interval by the chosen extensions. Fix the tag as well as the edge and pair throughout a tuple. Every tuple entry then uses the same active copy of its assigned edge. Its coefficient occurs once in its balance equation, with absolute multiplier one before tapering. For each new entry choose a padded cell avoiding the earlier entries. Its coefficient affects none of their equations, even if a different copy elsewhere is inactive. Thus successive exposure gives the factor bound in the proof of Lemma~\ref{treebins}. More precisely, by \eqref{eq:H12} either the locus of the assignment is impossible by distance to $Y_{g_0}$, or the private coefficient at tuple distance $a$ has multiplier at least $U/(8MC_2)$ at a dyadic $a/2\le U<a$. The distance $a$ includes all auxiliary vertices. We use only the necessary affine equalities for a common bin, not conditioning on winners. Use the observable local weight bound from Lemma~\ref{cyclic}, the maximum individual weight $Q$, and sum over the fixed finite assignment list, increasing the tuple length by a constant depending on the list if necessary. We obtain simultaneously weight at most $P_*K$ of assigned label vertices of each class $R\le h_a<2R$ in every width-$R$ bin of each edge. All endpoint conventions and tie choices may be made as in the proof of Lemma~\ref{treebins}.
\end{proof}

\section{Final routing}

To route the bin orders around a cycle, we need to bound the movement of each label and ensure that the images cover every intervening segment.

\begin{lemma}[Label oscillation]\label{oscill}
For a nonexceptional label $a$, any $x,y\in F_a$ satisfy
\[
 d_*(g(x),g(y))\le P_*h_a.
 \tag{H13}\label{eq:H13}
\]
\end{lemma}
\begin{proof}

In a one-tag ball use the actual common lift. Each individual profile difference is at most $2C_0 b h_a$ by \eqref{eq:H7}, and the normalized sums obey the same bound by the comparison for $\gamma$. Radial differences are bounded by $200\Delta$, so the raw score differences there are at most $P_*h_a$. Noises on this common star differ by at most $\mathcal N h_a$. Apply the tree coordinate formula to the finite star. On a two-tag ball all vertices reconstruct in the interior of the same long edge with no competing scores, by the collar bounds and forbidden-set rule, and the same estimate follows using its common copy. No global Lipschitz assertion for $g$ in the minimized metric $\delta$ is needed.
\end{proof}

\begin{lemma}[Routing on a cyclic host]\label{cycroute}
Given the weights of Lemma~\ref{cycbins}, routing gives a noncontracting embedding in a subdivision of $H_0$ with distortion at most $P_*D$.
\end{lemma}
\begin{proof}
Use bins of width $4U_0$ per oriented edge as in Lemma~\ref{treeroute}. By \eqref{eq:H11} original vertices assigned to one bin have graph diameter at most $\Delta D_0$, and hence are within $2\Delta D_0$ of a common anchor. For each $R$ the nonexceptional ancestor labels of these vertices have positions within $P_*R$ of a fixed position of the bin by \eqref{eq:H13}. The corresponding metric ball intersects each base edge in intervals of total length at most $O(P_*R)$, with at most three intervals: from the two ends and possibly one interior interval. Thus Lemma~\ref{cycbins} bounds their weight by $P_*K$. Sum over dyadic $R$ and include the entire exceptional weight charged in H.5. As in T.8 choose a minimizing tree from the list, use the local forest paths, pay any extra connection to the anchor by the disjoint paths to boundary roots, and order each bin by first visits on a doubled tour. The cost is at most $P_*K$ per bin.

A point requiring attention for a cyclic host is that a whole edge need not be traversed by paths in the input merely because both its junctions are represented. Here every internal host edge is covered by interpolating the temporary positions along the projected graph geodesic $P_e$ in its lifted chart. By Lemma~\ref{star} the auxiliary endpoints reconstruct at their nominal vertices and enlarging the chart preserves the locations. For a short edge this is a one-tag graph path, whose images join its two nominal endpoints inside a tree star. For a long edge the path is in the two incident tags with paired crossings of this very link, by Lemma~\ref{lifts}; in the two-star tree chart the locations on the crossing edges agree with the single-edge formula. By the same star estimate (Lemma~\ref{star}), every consecutive image pair is joined in that chart by a path of length at most $U_0$. The same argument covers the nominal part of a terminal edge. For visits farther along a genuine terminal extension, take a shortest graph path from the last such original vertex to the junction: in the base temporary metric graph the terminal portion is a pendant interval, necessarily traversed. In each case all graph-path interior vertices are original vertices because auxiliaries are pendant. A vertex strictly inside a positive-length host edge can only be assigned to that edge. No edge interior in the lifted tree contains a branch point.
An open subinterval of length $2U_0$ on the route between its ends
cannot be skipped by steps of length at most $U_0$. An entire edge
skipped in one step has length at most $U_0$.
Therefore no full bin is missed in an intervening open interval, and between consecutive occupied bins or a junction and the next occupied bin the temporary gap is at most $12U_0$, allowing endpoint bins. This also covers an empty internal edge between two junctions.

Concatenate the ordered bins along each edge, retaining auxiliary vertices as internal junctions, with graph distances as gaps, as in T.8. Use only the needed part of each terminal ray, extending unused pieces by arbitrary positive lengths. The transition cost is at most $\Delta D_0$ by \eqref{eq:H11}. Even if a temporary edge has zero length, all its assigned points are in one bin; with no assigned points use the graph distance of the distinct junctions. Every path along the final metric graph between original images gives non-contraction by the graph triangle inequality. For an original graph edge Lemma~\ref{star} joins the temporary positions by a path of length at most $U_0$ within one star or along the common link. Each edge segment on this path can meet only a bounded number of ordered bins, allowing their full endpoint orders, even for ties. There are at most $b$ such segments. Hence the routed expansion is at most $P_*K\le P_*D$, since $D_0/D$ depends only on $H_0$ and $W$ is polylogarithmic. To realize the result in the prescribed original topology, reinsert the cuts and unused portions with lengths larger than the entire used network length, including the gaps between a retained stub and its former opposite endpoint. This cannot shorten any used distance.
\end{proof}

\section{Finite checks, unsuccessful guesses and running time}

All guesses have polynomially many choices for fixed $H_0$: combinatorial subgraphs, cuts, short forests, scale gaps, marked vertices, sign tests, tags and representatives. Continuous witness positions and actual host lengths are not guessed. All lift data used in the construction come from bounded neighborhoods for breadth-first search and bounded reduced paths for the quotient minima. The base LP and the adaptive path tests use polynomial-size rational data with the bounds of L.8. The true guess survives every path-test restart. Basic solutions, adaptive updates, normalized sums, clipping and private grids have polynomial bit lengths by the same analysis. A guessed type not realizing the prescribed topology is discarded.

We must bound the expected running time even for guesses admitting no witness. Reject inconsistent discrete data or undefined constructions; verify the pseudometric and edge bounds needed for calls to L.3 and the final vertex-weight bounds used in T.7. The padding routines terminate in bounded expected repetitions on any finite rational pseudometric. For the final random coefficients, one may check \eqref{eq:H12} as a necessary condition for every possible assignment in advance. The chosen star, affine scores and candidate balancing pair are explicit. To test whether a given pair and edge location can occur, allow the grid coefficients to range over $[0,1]$ and impose the linear maximizing-pair inequalities \eqref{eq:T9} and the affine balance location on that edge, as in the proof of Lemma~\ref{treebins}. Use closed intervals so all ties are included. Reject if any such feasible assignment violates \eqref{eq:H12}, if an artificial prolongation could be used beyond its nominal end, or if the chosen extension bound does not ensure a distinct maximizing pair. Strict prolongation can be tested by maximizing the excess. These checks pass for the true guess since the previous estimates used only coefficients in $[0,1]$. The weighted sampling bound now guarantees bounded expected trials on every guess reaching that step, using the \emph{observed} crowd constant as in the proof of Lemma~\ref{treebins}. Verify any needed location, routing or topology conditions thereafter and measure the finished layout; no such check can reject the witnessing guess. The number of restarts preceding the random coefficients is capped exactly as in L.8.

\begin{proof}[Proof of Theorem~\ref{host}]
For a witnessing guess, the fold and Lemmas~\ref{tags}--\ref{liftproj} give the consistent finite data used by the search. Lemma~\ref{cutoff} bounds the charts to be tested. The feasible witness and Lemma~\ref{adaptive} yield a successful rounding, and Lemma~\ref{cyclic} controls the label density. Lemmas~\ref{chartsep}--\ref{private} give the separation and perturbation estimates for Lemma~\ref{cycbins}. Lemmas~\ref{oscill} and~\ref{cycroute} then give distortion at most $P_*D$. Taking the best measured output over successful guesses and the line fallback preserves the bound. The checks above give polynomial expected bit cost for each fixed host.
\end{proof}

\Needspace{10\baselineskip}
\section*{Part A. A finite list of spanning trees}
\setcounter{section}{0}\setcounter{theorem}{0}
\renewcommand{\theHsection}{A.\arabic{section}}
\renewcommand{\thesection}{A.\arabic{section}}

We use a polynomial-size list of spanning trees of $G$ (repetitions allowed), sampled uniformly from the list, with
\[
W=\max_{xy\in E}\mathbb E_T d_T(x,y)=\log^{O(1)}(2n).
\tag{A1}\label{eq:A1}
\]
Hence $\mathbb E_T d_T(x,y)\le Wd_G(x,y)$ on every pair. These are actual subgraph trees. The distributional theorem is classical; see e.g. Abraham, Bartal and Neiman~\cite[Theorem 1]{ref4}. To specify how to obtain a finite list with polynomial resources, we include a reduction using only the polynomial-time average-stretch theorem of Elkin, Emek, Spielman and Teng~\cite[pp.~2--3]{ref2} for simple unweighted graphs. No oracle for exact sampling from a distribution on trees is needed.

The replacement by length-two paths below lets us use the simple-graph version of the stretch bound. The reweighting follows the spanning-tree game of Alon et al.~\cite{AKPW}.
Given positive rational edge demands $p_e$ summing to one, put $m=|E|$. Replace each edge $e$ by $\lceil m p_e\rceil$ internally disjoint length-two paths on fresh intermediate vertices, obtaining a simple unweighted graph with at most $4m$ edges. In a low-average-stretch spanning tree of this graph, the two-edge paths present in full give, on suppression of their midpoints, a spanning tree $T$ of the original graph: all remaining new vertices are leaves. For each copy of $e=xy$, the sum of the two edge stretches is at least the tree distance between $x$ and $y$, namely $2d_T(x,y)$. Thus $\sum p_e d_T(e)\le B$ for a polylogarithmic $B$ independent of the demands. Here $d_T(e)$ denotes the distance between the endpoints of $e$.

Start with weights one and take $N=n^2$ rounds. In each round normalize the weights to probabilities $p_e$, take such a tree, then multiply each weight by $1+d_T(e)/n$. Total weight increases by a factor at most $1+B/n$, while for each edge the log of its weight increases by at least $d_T(e)/(2n)$. Therefore the uniform list of these $N$ trees has $W\le2B+2n\log(m)/N$. All weights have polynomial bit lengths. This argument uses edge demands, not changes in the lengths defining $d_G$.

\Needspace{10\baselineskip}
\section*{Declarations}
\declaration{Formal verification and availability}
For each fixed connected host with an edge and every connected
unweighted input graph, \texttt{every\_connected\_graph} bounds the
expected number of bit operations of a randomized procedure defined
in Lean, including the cost of unsuccessful candidates. This count
is polynomial. Every output is a noncontracting embedding with
distortion at most $C(H_0)c\log^{31}(2n)$. The logarithmic exponent
is specific to the formal proof. Lean verifies the bounds for the
specified cost model. It does not execute the procedure or certify
the running time of an extracted implementation.
Theorems~\ref{line} and~\ref{tree} and the bounded-leaf corollary
have no separate formal statements.
The \href{https://github.com/aadrianvv/kiwi-math-slopdrop/blob/a2cbd60fc492fa720af9c47481b97e2d5d6dc445/formalization/R412-SCOPE.md}{formalization notes}
in the \href{https://github.com/aadrianvv/kiwi-math-slopdrop/blob/a2cbd60fc492fa720af9c47481b97e2d5d6dc445/results/graphs-and-algorithms/r412-fixed-host-metric-embedding/PROOF.md}{archived version}~\cite{Archive}
give the precise scope and sources of the Lean proof.

To accommodate Hexagon's file limits, the sources of the
1,664 project modules are stored
as JSON data indexed by \path{anc/formalization/sources.json}. Running
\texttt{python3 anc/replay.py} from the extracted ZIP's root directory
automatically reconstructs the original source files, verifies their
SHA-256 checksums and replays the proofs. On four cores the full replay took
76 minutes in the January 2027 checks.

The file \path{anc/chronology.json} contains the earlier proofs for the line, the tree and the fixed host
and the GitHub record of the merge of 14~December 2026
(commit \texttt{c30461b4e2}).

\Needspace{18\baselineskip}
\provenance
This paper adapts the proof in my archive~\cite{Archive}, whose mathematical
texts are licensed under \href{https://creativecommons.org/licenses/by/4.0/}{CC BY 4.0}.

I asked small swarms of AI agents to identify open problems in
mathematics and try to solve them. OpenAI's GPT-6.3 and GPT-6.2 Astra
agents did most of the work on the proofs, formalized the results in
Lean and drafted and revised the manuscript. I credit the agents with
all the key new ideas. Anthropic's Claude Fable 5.2
reviewed the arguments and the exposition.

I am an MSc student in mathematics and am not affiliated with any
research group. This topic is outside my area of expertise, and I do
not understand most of the arguments in this paper. Nevertheless, I
had independent agents check the arguments line by line and later
had them formalize the fixed-host approximation theorem in Lean, so I believe that what I present is correct.

Other models helped maintain the repository. \par\smallskip
An earlier draft of this paper appeared in version~4.0.0 of the archive on 31 December 2026 (\doiref{10.5281/zenodo.25844374}).

\funding
I received no external funding for this work and have no competing
interests to declare.\par

\end{document}